\documentclass[12pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=5.65in,textheight=8.3in,headheight=16pt,centering]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,microtype,xcolor}
\definecolor{ink}{RGB}{14,65,88}
\usepackage[colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink,pdfauthor={David Ganz},pdftitle={Real algebraic closure and universality of fractional graph ranks},pdfsubject={Graph theory, rank metric and transcendence}]{hyperref}
\numberwithin{equation}{section}
\newtheorem{main}{Theorem}

\newtheorem{thm}{Theorem}[section]
\newtheorem{lem}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{defn}[thm]{Definition}
\newtheorem{ex}[thm]{Example}
\newtheorem{remark}[thm]{Remark}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathbb F}
\newcommand{\cH}{\mathcal H}
\newcommand{\cS}{\mathcal S}
\newcommand{\cK}{\mathcal K}

\newcommand{\rk}{\operatorname{rk}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\trdeg}{\operatorname{trdeg}}
\newcommand{\ch}{\operatorname{char}}
\newcommand{\eps}{\varepsilon}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\newcommand{\ov}[1]{\overline{#1}}
\newcommand{\de}{\delta}
\title{\vspace{-1.5em}\bfseries Real algebraic closure and universality of fractional graph ranks}
\author{David Ganz}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
We construct a real closed subfield of the real numbers of infinite transcendence degree whose elements in the unit interval are integer deficits of fractional graph ranks. A single finite graph for each deficit works simultaneously for real and complex projective rank of its complement, the fractional Haemers bound over every field of characteristic different from two, and the infimum over all fields. Given a finite real tuple, graph values on one common rational affine scale preserve its whole ideal of rational polynomial identities and any prescribed finite list of polynomial signs. In particular every algebraic matroid of a finite real tuple occurs. The graphs can share an integer Shannon capacity attained in one use.

The proof uses two operations on finite shift chains. Restricting polynomial equations to the images of powers permits nonintegral coefficients in a rank recurrence. The spectral projection of multiplication in a finite field extension then implements real algebraic closure. A second operation splits shortened chains into residue classes and yields algebraically independent Mahler values. We give the reduction from approximate matrix equations to graphs, including the passage from variable to equal ranks for nonsymmetric idempotents.
\end{abstract}

\section{Introduction and results}

An orthogonal representation can assign a subspace of dimension $r$ to each vertex of a graph, using mutually orthogonal subspaces on adjacent vertices. In dimension $m$ the cost is $m/r$. The infimum of these costs is the projective rank. The definition invites an arithmetic question. How much of the arithmetic of real numbers can occur in an infimum of ratios of two dimensions attached to a finite graph?

For a finite simple graph $G$, define its set of values under consideration by
\begin{align*}
 \mathcal V(G)=\{&\xi_f^{\R}(\ov G),\ \xi_f^{\C}(\ov G),\
                 \inf_k\cH_f(G;k)\}\\
 &{}\cup\{\cH_f(G;k):\ch k\ne2\}.
\end{align*}
The symbols $\xi_f^\R,\xi_f^\C$ mean the real and complex projective ranks. The fractional Haemers bound $\cH_f$ uses a block matrix with identity diagonal blocks and zero blocks on distinct nonadjacent pairs. Precise conventions appear in Section~\ref{sec:graphs}. The infimum over $k$ includes characteristic two. We say that $G$ has \emph{common value} $r$ if $\mathcal V(G)=\{r\}$.

\begin{main}[A real closed field]\label{main:field}
There is a countable real closed subfield $\cK\subset\R$ of infinite transcendence degree with the following property. For every $\alpha\in\cK\cap[0,1]$ a finite simple graph has common value
\[
                       N-\alpha
\]
for some integer $N$. In particular one may take any real algebraic number in this interval. One can require that none of the finite-dimensional ratios defining the displayed parameters attains the common value, even for rational $\alpha$.
\end{main}

The assertion about nonattainment means that no equal-rank representation and no block fitting matrix over any of the indicated fields realizes the value. In fact the examples have a strict gap above the common value in characteristic two. The formula does not prescribe $N$ in advance. Thus, for example, values in $(1,2)$ are not being asserted to fill a dense subset of that interval.

An explicit subfield contained in $\cK$ is the real algebraic closure inside $\R$ of
\begin{equation}\label{eq:mahlerfield}
 \Q\left(\sum_{i=0}^{\infty} c^{-i}2^{-2^i}: c=3,4,\ldots\right).
\end{equation}
These generators are algebraically independent. The graph construction uses only finite matrix data for each value. The very small terms of the series come from a change of exponent in a recurrence and do not appear as coefficients of the matrix equations.

Write $\mathcal I(x)$ for the kernel of evaluation at $x\in\R^s$ on $\Q[X_1,\ldots,X_s]$. It is a prime ideal. In the following theorem a single affine function is applied entrywise to a tuple.

\begin{main}[Polynomial identities and signs]\label{main:tuple}
Let $x=(x_1,\ldots,x_s)$ be a finite nonempty real tuple. Fix a finite set $\mathcal P$ of rational polynomials in $s$ variables. There exist finite graphs $G_i$ of common values $r_i$ and rational numbers $a,b$, $b>0$, such that, writing $z_i=a+b r_i$,
\begin{align*}
 \mathcal I(z)&=\mathcal I(x),\\
 \operatorname{sign}P(z)&=\operatorname{sign}P(x)
                       &&(P\in\mathcal P).
\end{align*}
All graphs can be connected of diameter two. A single positive integer $T$ can be used for the whole list so that, for each $i$,
\[
 \alpha_{\rm ind}(G_i^{\boxtimes j})=T^j\quad(j\ge1),
 \qquad \Theta(G_i)=\vartheta(G_i)=T .
\]
Here $\alpha_{\rm ind}$ is the independence number, $\boxtimes$ the strong product, $\Theta$ the Shannon capacity and $\vartheta$ the Lov\'asz number.
\end{main}

The identity statement quantifies over \emph{all} polynomials, with only the sign statement limited to a finite list. For arbitrary input reals the assertion is existential. Even at a single coordinate, equality of all strict comparisons with rationals would force equality of the real numbers, which cannot hold universally using countably many graphs and rational affine maps.

\begin{main}[Algebraic matroids]\label{main:mat}
For every finite real tuple $x$ there are graphs as in Theorem~\ref{main:tuple} with
\[
  \trdeg_\Q\Q(r_i:i\in I)=\trdeg_\Q\Q(x_i:i\in I)
\]
for every subset $I$ of the index set. A finite point configuration in a real affine space can be represented by a rectangular array of the unscaled values $r_i$, preserving all oriented affine determinant signs of the configuration and the algebraic matroid of the entries.
\end{main}

The rank function on the right is the algebraic matroid of the entries over $\Q$. The result concerns matroids of real tuples. In particular the ground field of a matrix used in defining $\cH_f$ and the field over which we take transcendence degree play different roles. See \cite{Rosen,RST,Cartwright} for background on algebraic matroids and further structures on them.

\subsection{Relation to earlier work}

Shannon \cite{Shannon} introduced the zero-error capacity problem and Lov\'asz \cite{Lovasz} used orthogonal representations to determine the capacity of the pentagon. Haemers \cite{Haemers} gave a rank upper bound. The fractional bound, originating in work of Blasiak \cite{Blasiak}, is developed by Bukh and Cox \cite{BC}. In particular dependence on the characteristic is a substantive issue in comparing graph parameters. Our common-value conclusion includes an infimum over fields, for which the estimates must survive a change of characteristic.

Man\v{c}inska and Roberson \cite{MR} introduced projective rank in connection with quantum homomorphisms. Hogben, Palmowski, Roberson and Severini \cite{HPRS} discuss its formulation through higher-dimensional orthogonal representations. The irrationality question is recorded in Palmowski's thesis \cite{Palmowski}. Projective packings, synchronous correlations and tracial variants of graph parameters arise in several related approaches \cite{Paulsen,Dykema}. The asymptotic spectrum framework of Zuiddam \cite{Zuiddam} and its quantum versions \cite{LiZ} distinguish many parameters which can have the same behavior on simple graphs. We will match several values exactly while keeping a third invariant, the capacity, elementary on the resulting graphs.

We use the conjugacy gadgets in Slofstra's construction of linear systems \cite[Section 4]{Slofstra}. The underlying connection between operator equations and combinatorial constraints is also important in graph isomorphism games \cite{Atserias,RS}. Our use requires estimates for arbitrary fields with two invertible, including systems having only approximate solutions in growing dimensions. We give the identities explicitly. An intermediate point is the extraction of a general signed sum of noncommuting words from a pair of annihilation constraints.

The rank errors used here are related to normalized rank approximation of algebras \cite{AP}. We quotient sequences by errors of relative rank tending to zero in one direction of the proof. In the other direction we must bound the cost by a \emph{linear} function of the defect. A mere implication at zero defect could fail to control the supremum of a graph objective carrying a fixed finite penalty.

\subsection{Organization}

Sections~\ref{sec:syntax}--\ref{sec:ops} introduce the field of controlled rank fractions. Sections~\ref{sec:rec}--\ref{sec:closure} prove it real closed by a matrix recurrence and a choice of basis in a finite extension. Sections~\ref{sec:series} and~\ref{sec:indep} supply the independent generators. One theorem from transcendence theory enters there, Nishioka's specialization theorem \cite{Nishioka,AF}. It is unnecessary for the realization of real algebraic numbers.

Sections~\ref{sec:graphs}--\ref{sec:penalty} prove the graph conversion. This part works for any controlled fraction. Sections~\ref{sec:padding}--\ref{sec:applications} develop the common-scale realization and its consequences. The proofs of the principal assertions are assembled there. We include a quantitative refinement for graphs with rational unattained optima.

\tableofcontents

\section{Polynomial systems and rank errors}\label{sec:syntax}

\subsection{The two demands on a system}

All relations used to build a graph have coefficients in $\Z[1/2]$. A \emph{sign} is a variable $x$ with the relation $x^2=1$. We use the formal operation $*$ on the free associative algebra in the signs which fixes each sign and each scalar and reverses every word. We always include the reversal of each equation. An \emph{event} is the expression
\[
                         P_x=\frac{1+x}{2}.
\]
The complementary event is $P_{-x}=1-P_x$. When needed, an event representing a more general expression is introduced by a new sign and an equation. In an approximate solution it is the event of the new sign whose rank we observe.

On evaluation, $1$ means the identity matrix in a common dimension $D>0$. A field is called admissible if $2\ne0$ in it. A system is a finite list $\mathcal A$ of polynomial equations $p=0$ of the stated kind, including the sign relations. For a tuple of matrices $X$ over an admissible field set
\[
                     \eta(X)=\max_{p\in\mathcal A}\rk p(X).
\]
Neither self-adjointness nor unitarity is imposed when testing the following bound.

\begin{defn}\label{def:control}
A number $s\in[0,1]$ is \emph{controlled} if a system $\mathcal A$ and a distinguished event $P$ satisfy both conditions below.
\begin{enumerate}
\item There is a finite constant $C$ such that in every dimension, over every admissible field, for every tuple $X$,
\begin{equation}\label{eq:control}
           |\rk P(X)-sD|\le C\eta(X).
\end{equation}
\item Over $\R$ and each admissible field there is a sequence of tuples in dimensions tending to infinity, with $\eta(X)/D\to0$. Each sign in these tuples is a symmetric involution for ordinary transpose. The distinguished event is a coordinate projection in the indicated basis.
\end{enumerate}
Let $\cS$ denote the set of controlled numbers and put $\cK=\Q(\cS)$.
\end{defn}

In the second condition we use exact involutions even when the other equations have errors. A coordinate projection is a diagonal matrix with only zeros and ones on its diagonal. Over a field of odd positive characteristic a symmetric matrix need not be diagonalizable. The coordinate requirement on the distinguished event avoids using a spectral theorem in that setting.

Equation~\eqref{eq:control} and the second condition imply uniqueness of the controlled number for a fixed system and event. Thus $\cS$ and $\cK$ are countable. Zero and one belong to $\cS$ by forcing a sign equal to $-1$ or $1$ respectively.

\subsection{Calculus for errors}

For matrices of the same shape write $A\simeq_q B$ if $\rk(A-B)\le q$. We also write $A=B+O_{\rk}(q)$ if this rank is bounded by a constant times $q$. In equations of real numbers we use ordinary $O$ notation. All implied constants are independent of the field and the ambient dimension. They may depend on fixed systems and fixed coefficient matrices. Dependence on a power index, cutoff or error tolerance will be displayed.

The following elementary rules will also apply to rectangular matrices. In particular we use
\begin{equation}\label{eq:metric}
 |\rk A-\rk B|\le \rk(A-B),\qquad
 \rk(C(A-B)D')\le\rk(A-B).
\end{equation}
Subadditivity gives the triangle inequality. Changing one argument of a product costs at most the rank of the change. Telescoping across the factors gives, for example,
\[
 A^h-B^h=\sum_{j=0}^{h-1}A^j(A-B)B^{h-1-j}
\]
and hence a cost at most $h\rk(A-B)$. Repeated use of these rules controls any fixed polynomial by a constant times the maximum error of its arguments. Scalar multiplication by a nonzero field element preserves rank, irrespective of the size of that scalar as a real or rational number.

\begin{lem}[Repair of one relation]\label{lem:repair}
For a square matrix $X$ there is an involution $X_0$ with
\[
                     \rk(X-X_0)\le \rk(X^2-I).
\]
For a square matrix $A$ there is an idempotent $A_0$ with
\[
                     \rk(A-A_0)\le \rk(A^2-A).
\]
In the real symmetric case the repairs can be taken real symmetric.
\end{lem}
\begin{proof}
The kernel of the displayed polynomial in the matrix is invariant under the matrix. Retain the action there and use identity on a complement for $X$, or zero for $A$. The rank cost is bounded by the codimension of the kernel. In a real inner product space a symmetric matrix preserves the orthogonal complement of every invariant subspace, so use that complement.
\end{proof}

It follows that in proving \eqref{eq:control} it suffices to consider exact signs. Indeed repair each one separately at cost at most $\eta(X)$, obtaining an exact-sign tuple $X_0$. Every other relation then costs at most $C_1\eta(X)$ and the readout changes by at most $\eta(X)$. The constants need only the finite list of expressions. This argument repairs no collection of simultaneous commutation or partition relations.

\begin{lem}[Rank of an approximate splitting]\label{lem:blocks}
Suppose $E_1,\ldots,E_l$ are idempotents with
$\rk(E_iE_j)\le q$ for $i\ne j$. Then
\[
  0\le\sum_i\rk E_i-\rk\left(\sum_i E_i\right)\le 2l(l-1)q.
\]
If $\rk(I-\sum_i E_i)\le q$, then $\sum_i\rk E_i=D+O(q)$ for fixed $l$.
\end{lem}
\begin{proof}
Let $U$ be the block row of the $E_i$, and $V$ their block column. Then $UV=\sum E_i$ and $VU$ differs from $\diag(E_i)$ by rank at most $l(l-1)q$. Consequently $V(UV)U=(VU)^2$ differs from the same diagonal by rank at most $2l(l-1)q$. Its rank is at most that of $UV$. The reverse estimate is subadditivity. The last conclusion uses \eqref{eq:metric}.
\end{proof}

When a relation calls for an event $P$ to be contained in an event $Q$, we use \emph{both} $PQ=P$ and $QP=P$. When we partition an event we impose the sum equation and both zero products on distinct parts. We may include the containment equations for the parts explicitly. A partition of the identity may have zero parts.

\subsection{Partial maps}

Given two event expressions $P,Q$, introduce two fresh signs $x,y$ and write
\[
             W=xyP,\qquad W^*=Pyx
\]
when $P$ is fixed by reversal. Require
\begin{equation}\label{eq:partial}
 W=QWP,\qquad W^*W=P,\qquad WW^*=Q ,
\end{equation}
and their reversals. Endpoints used below are events, or sums of orthogonal parts with the same reversal convention. We call these partial map equations.

\begin{lem}\label{lem:partial}
If the equations and their reversals cost at most $q$ and the endpoints are idempotent to rank $O(q)$, then
\[
          \rk P=\rk W+O(q)=\rk Q+O(q).
\]
For coordinate projections whose ranks differ by $e$, signs can be chosen to be symmetric permutation matrices giving residual ranks at most $e$. Any bijection between subsets of the two coordinate sets missing at most $e$ positions on each side can be used, at a cost $O(e)$.
\end{lem}
\begin{proof}
The products give the two upper estimates for endpoint ranks in terms of $\rk W$, and the support gives the other direction. In the coordinate setting match as many positions as possible and extend the matching to a permutation on the ambient basis. Every permutation is a product of two involutions. On a cycle labeled modulo its length the translation by one factors as reflections $i\mapsto-i$ followed by $i\mapsto1-i$, and the factorizations can be taken simultaneously on all cycles. Restricting the resulting matrix by $P$ gives the claimed word. Its reversal is transpose. For a maximal matching the initial equation is exact and the two other residuals have rank at most $e$. An incomplete matching loses at most the total number of unmatched coordinates, by comparison to the partial permutation vanishing on them.
\end{proof}

Reversal on arbitrary matrix assignments is always evaluated as a separate word. Even for exact signs it need not agree with transpose. The proofs of rank bounds use the displayed products explicitly.

\subsection{Restriction to a nearly invariant subspace}

A central point in the sequel is the ability to reuse the \emph{same} finite list of relations on many images. No projection onto any such image has to occur in the list.

\begin{lem}[Restriction]\label{lem:restrict}
Let a system control $s$ via $P$. Let $L$ be any subspace of the ambient space $V$, and suppose that for every generator $x$ the composite
\[
              L\hookrightarrow V
                 \xrightarrow{x} V\longrightarrow V/L
\]
has rank at most $q$. If each equation of the system has rank error at most $\eta$, then
\[
                 \dim P(L)=s\dim L+O(\eta+q).
\]
The same conclusion holds if the only bound on the equations is that each residual, as a map from $L$ to $V$, has rank at most $\eta$.
\end{lem}
\begin{proof}
The assertion for $L=0$ is immediate. Otherwise choose any complement of $L$. Set the lower left block of each generator equal to zero. The rank changes by at most $q$ per generator. Every fixed polynomial changes by rank $O(q)$, including the polynomials for sign and reversal equations. The new matrices are upper block triangular, and the upper left block of a polynomial in them is the corresponding polynomial in their upper left blocks, including for constant terms. Residuals on $L$ now have ranks $O(\eta+q)$. Apply \eqref{eq:control} in dimension $\dim L$. The modified event on $L$ takes its values in $L$, and its rank as a map into $V$ differs from the original one by $O(q)$. This proves both versions.
\end{proof}

For example if $L=\im T^h$ and $\rk(xT-Tx)\le\eta$, then $q=h\eta$ suffices for that generator, since
\[
 \rk(xT^h-T^h x)\le h\eta
\]
and the second term has image in $L$. Near invariance does not require an invariant complement. This feature will allow one to obtain a coefficient in a recurrence for the rank of \emph{every} power.

\section{Arithmetic of the controlled fractions}\label{sec:ops}

We establish the first closure property,
\begin{equation}\label{eq:field}
                       \cS=\cK\cap[0,1].
\end{equation}
The forward models and the estimates in arbitrary representations have different requirements. We treat both at each step.

\begin{lem}[Free choice of large dimensions]\label{lem:arbitrary}
If a system has the approximations in Definition~\ref{def:control}, it has them in every sufficiently large dimension with relative error tending to zero. The signs can remain symmetric involutions and the readout a coordinate projection.
\end{lem}
\begin{proof}
Fix the field. For any $\eps>0$ choose one model of size $d$ with error at most $\eps d$. In dimension $D$, take $\lfloor D/d\rfloor$ copies and fill the remaining space by setting all signs to identity. The resulting relative error is at most $\eps+d/D$. For a sequence of tolerances tending to zero choose increasing dimension thresholds such that the second term is at most the current tolerance beyond each threshold. This works separately over each field, as required.
\end{proof}

\begin{prop}[Linear arithmetic]\label{prop:linear}
The set $\cS$ is closed under complements, sums staying in $[0,1]$, nonnegative differences, and division by positive integers.
\end{prop}
\begin{proof}
For the complement replace a distinguished sign by its negative in the readout, using exact signs when proving the estimate. For a sum $a+b\le1$ put independent systems for $a,b$ in the common ambient space. Use a new event partitioned into two events whose ranks are compared to the two readouts by \eqref{eq:partial}. Lemmas~\ref{lem:blocks} and~\ref{lem:partial} give the required linear estimate. For the approximations take models of the two systems in a common large dimension by Lemma~\ref{lem:arbitrary}. Independently choose disjoint coordinate sets of sizes $\lfloor aD\rfloor,\lfloor bD\rfloor$. Compare them to the readouts by partial maps. Their size errors are $o(D)$ by \eqref{eq:control}.

For $a\ge b$ partition the readout for $a$ into two parts and compare one to the readout for $b$. Use the other as result. In an approximate model choose the first part inside the coordinate readout for $a$ of size the smaller of the two readout ranks, losing $o(D)$ on the comparison. To divide $a$ by a positive integer $n$, partition the event for $a$ into $n$ parts and compare them to the first part. In the forward construction choose coordinate parts differing in size by at most one. The rank estimates follow from the two lemmas as for a sum. Every extra equation is imposed with its reversal.
\end{proof}

\begin{prop}[Multiplication and division]\label{prop:prod}
For $a,b\in\cS$ the product $ab$ belongs to $\cS$. If $0\le a\le b$ and $b>0$, then $a/b\in\cS$.
\end{prop}
\begin{proof}
Let $P$ be an event, initially free. Impose a fresh system for $b$ in the corner selected by $P$. More precisely, require the generators $x$ of this system to commute with $P$, and replace each of its equations $p=0$ by $PpP=0$. Keep the sign relations on the full space. If the old readout was $Q$, use a fresh event $R$ forced equal to $PQ$. Reversals are included.

In a test of the bound with exact signs, $P$ is idempotent. The commutators show near invariance of $\im P$ for every generator. For a fixed polynomial $p$, its commutator with $P$ has rank $O(\eta)$ by the product rule for commutators. Thus $pP$ differs from $PpP$ by rank $O(\eta)$. The second form of Lemma~\ref{lem:restrict} gives
\[
                   \rk R=b\rk P+O(\eta)
\]
since $PQ$ and $QP$ differ by rank $O(\eta)$. Conversely for coordinate $P$ use the approximations for $b$ on its image with identity signs on the complementary coordinates. This incurs $o(D)$ residuals whenever $\rk P$ grows proportionally to $D$. If the corner has size $o(D)$ even arbitrary identity signs on it have acceptable cost. The product readout can be chosen as the exact coordinate product.

Taking $P$ equal to the first system's readout for $a$ proves multiplication. For division leave $P$ free and compare $R$ to an independent readout controlling $a$. Then
\[
                  |b\rk P-aD|\le C\eta.
\]
The desired bound on $P$ follows since $b$ is fixed positive. In the forward direction use $\lfloor (a/b)D\rfloor$ coordinates for $P$ and the applicable corner construction above. The comparison loses $o(D)$.
\end{proof}

\begin{proof}[Proof of \eqref{eq:field}]
Write an element in the right side as a ratio of integer polynomials in a finite tuple from $\cS$. Reverse both signs if needed to make the denominator positive. The numerator is then nonnegative and at most the denominator. Expand both as differences of sums of monomials with positive integer multiplicity. Divide every summand by a common integer larger than the sum of all multiplicities. Every positive sum is now in the unit interval, since each monomial was there. Products, bounded sums, differences and the final quotient are allowed by Propositions~\ref{prop:linear} and~\ref{prop:prod}. The reverse inclusion is immediate.
\end{proof}

The proof gives arithmetic operations on systems without assuming any way to compare arbitrary controlled numbers algorithmically. For example the construction for a quotient uses the promise that the denominator is positive. A constant for its estimate can be computed from a positive rational lower bound for that denominator and the constants of the input systems.

\section{A recurrence with controlled coefficients}\label{sec:rec}

The coefficients in the next theorem are real numbers. They are not put into the matrices over an arbitrary field. Their only occurrence in the equations is through systems controlling fractions.

\begin{thm}[Eigenvector realization]\label{thm:eigen}
Let $A=(A_{ij})$ be a $d$ by $d$ matrix with strictly positive entries in $\cK$. Suppose $A$ has a simple real eigenvalue $\rho>1$ with a strictly positive right eigenvector $v$ normalized by $\sum_i v_i=1$. Suppose every other eigenvalue has modulus less than one. Then $v_i\in\cS$ for all $i$. One system realizes all the coordinates as the ranks of the parts of a partition.
\end{thm}

For the proof it is helpful to display first the desired numerical consequence. We will arrange vectors of nonnegative integers $a(h)$ for $h\ge0$, all bounded coordinatewise by the ambient dimension $D$, such that
\begin{equation}\label{eq:rec}
 a(h)=A a(h+1)+O((h+1)\eta),\qquad \sum_i a_i(0)=D+O(\eta).
\end{equation}
Here and below an error on a fixed-dimensional vector is measured in the maximum norm. The unstable direction of this recurrence will be singled out by the boundedness of the sequence and the one normalization at time zero.

\begin{lem}[The numerical step]\label{lem:num}
Under the hypotheses of Theorem~\ref{thm:eigen}, \eqref{eq:rec} and boundedness as above imply $a(0)=Dv+O(\eta)$.
\end{lem}
\begin{proof}
Pass to the real quotient by $\R v$. Denote the quotient map by $\pi$ and the induced matrix by $\bar A$. Its spectral radius is strictly below one. In any fixed operator norm,
\[
             \sum_{i\ge0}(i+1)\|\bar A^i\|<\infty.
\]
Indeed in complex Jordan form the entries on each block are finite sums of $\binom{i}{j}\mu^{i-j}$ for fixed $j$ and $|\mu|<1$, including the finite powers of a nilpotent block. Writing $e_i=a(i)-Aa(i+1)$ and iterating to depth $n$ gives
\[
 \pi a(0)=\sum_{i=0}^{n-1}\bar A^i\pi e_i+\bar A^n\pi a(n).
\]
The last term tends to zero for the fixed tuple of matrices under consideration, since $D$ is fixed during this limit. Hence $\pi a(0)=O(\eta)$. The map $z\mapsto z-v\sum_i z_i$ factors through $\pi$, giving the conclusion by normalization.
\end{proof}

\subsection{Relations at the vertices of a directed multigraph}

Choose an integer $l_{ij}\ge A_{ij}$ for each entry. By \eqref{eq:field}, $A_{ij}/l_{ij}\in\cS$. More generally write
\[
                    A_{ij}=\sum_{e:j\to i}p_e
\]
with a finite set of arrows and controlled $p_e$. Multiple arrows and loops are allowed. The direction $j\to i$ is important. The power ranks at the source $j$ will contribute to a sum at the target $i$.

Partition the identity into events $E_i$. In each $E_i$ put a partial map $T_i$ from $P_i$ onto $Q_i$, with both endpoints contained in $E_i$. Impose \eqref{eq:partial} and the support equations $T_i E_i=E_i T_i=T_i$. For each arrow $e:j\to i$ add the following data.
\begin{enumerate}
\item Take an independent full-space system for $p_e$ with distinguished event $B_e$. Require each of its generators to commute with $T_j,Q_j,E_j$. There is no commutation requirement between different arrow systems.
\item Use an event $C_e$ satisfying $C_e=B_eQ_j$, and a partial map $W_e$ from $C_e$ onto an event $R_e$ in $E_i$.
\item Impose the intertwining relation
\begin{equation}\label{eq:arrow}
                  T_iW_e=W_eT_j C_e .
\end{equation}
\end{enumerate}
Finally require the $R_e$ for arrows arriving at $i$ to partition $E_i$. Include all reversals. The events $C_e$ of different arrows leaving $j$ need not be disjoint. The equations are still finite, even though our argument will use infinitely many powers.

\subsection{Deriving the recurrence}

Work with exact signs as permitted by Lemma~\ref{lem:repair}. Let all residuals have rank at most $\eta$. Put
\[
       a_i(0)=\rk E_i,\qquad a_i(h)=\rk T_i^h\quad(h\ge1).
\]
The second assertion in \eqref{eq:rec} follows by Lemma~\ref{lem:blocks}. To obtain the first, we trace a power across each incoming map.

\begin{lem}\label{lem:incoming}
For $e:j\to i$ and every $h\ge0$,
\begin{align}
 C_e T_j^h C_e&=T_j^h C_e+O_{\rk}((h+1)\eta),\label{eq:absorb}\\
 T_i^h W_e&=W_e T_j^h C_e+O_{\rk}((h+1)\eta).\label{eq:transport}
\end{align}
Here $T_i^0=I$ in expressions involving this convention.
\end{lem}
\begin{proof}
Omit subscripts and write $T=T_j$, $Q=Q_j$, $B=B_e$, $C=C_e$. Since $QT=T+O_{\rk}(\eta)$ and $B$ commutes with $T$ up to rank $O(\eta)$, for $h>0$
\[
 CT^h C=BQ T^h C+O_{\rk}(\eta)
       =T^h BC+O_{\rk}((h+1)\eta).
\]
Now $BC=C+O_{\rk}(\eta)$ by $B^2=B$ and the definition of $C$. For $h=0$ the equation follows from $C^2=C$.

To avoid accumulating a quadratic error in \eqref{eq:transport}, use \eqref{eq:absorb} only at $h=1$ for the following step. The supported map $TC$ satisfies $CTC=TC+O_{\rk}(\eta)$. Consequently
\[
                (TC)^h=T^h C+O_{\rk}(h\eta)\quad(h\ge1),
\]
by multiplying on the right by $TC$ at each step and replacing one $CTC$. Telescoping \eqref{eq:arrow} gives $T_i^h W_e=W_e(TC)^h+O_{\rk}(h\eta)$ for $h\ge1$. For $h=0$ use $W_e C_e=W_e+O_{\rk}(\eta)$.
\end{proof}

\begin{lem}\label{lem:sumrank}
For every $i$ and $h\ge0$,
\[
       a_i(h)=\sum_{e:j\to i}\rk(T_j^h C_e)+O((h+1)\eta).
\]
\end{lem}
\begin{proof}
Form the block row $U$ of incoming $W_e$ and the column $V$ of their reversals. Write $C_\Delta=\diag(C_e)$ and $M=\diag(T_j^h C_e)$, with the arrows in the same order. The partial map equations and the partition give
\[
 UV=E_i+O_{\rk}(\eta),\qquad VU=C_\Delta+O_{\rk}(\eta).
\]
In the second equation each off-diagonal entry $W_e^* W_f$ is small in rank by inserting $R_e R_f$ between its factors. This uses the reversed support equation even when the involutions are not symmetric.

The transported row in \eqref{eq:transport} gives
\[
 UMV=T_i^h E_i+O_{\rk}((h+1)\eta).
\]
The rank of the main term is $a_i(h)+O(\eta)$, by definition for $h=0$, and by right support for $h>0$. Conversely
\[
 V(UMV)U=C_\Delta M C_\Delta+O_{\rk}(\eta)
         =M+O_{\rk}((h+1)\eta)
\]
by \eqref{eq:absorb}. Taking ranks and using \eqref{eq:metric} twice proves the assertion.
\end{proof}

\begin{lem}\label{lem:coefficient}
For each $e:j\to i$,
\[
                \rk(T_j^h C_e)=p_e a_j(h+1)+O((h+1)\eta).
\]
\end{lem}
\begin{proof}
Again omit subscripts. Move $B$ to the left through the power to obtain
\[
              T^h C= B T^h Q+O_{\rk}((h+1)\eta).
\]
The partial map identities give the two comparisons
\[
 B T^h Q=B T^{h+1}T^*+O_{\rk}(\eta),\qquad
 B T^h Q T=B T^{h+1}+O_{\rk}(\eta).
\]
Thus $\rk(B T^h Q)=\rk(B T^{h+1})+O(\eta)$. Every generator of the coefficient system preserves $\im T^{h+1}$ up to rank $(h+1)\eta$ by commutation through the power. Lemma~\ref{lem:restrict} with $L=\im T^{h+1}$ now gives
\[
             \rk(B T^{h+1})=p_e\rk T^{h+1}+O((h+1)\eta).
\]
The argument uses the full coefficient system on the image. Merely fixing the ambient rank of $B$ would leave its rank on this image uncontrolled.
\end{proof}

Summing Lemma~\ref{lem:coefficient} in Lemma~\ref{lem:sumrank} proves \eqref{eq:rec}. Lemma~\ref{lem:num} then gives the first condition in Definition~\ref{def:control} for each $E_i$ with value $v_i$.

\subsection{Constructing the approximations}

We finish the proof of Theorem~\ref{thm:eigen}. This step also explains the role of the condition $\rho>1$.

A shift chain of length $t$ has coordinate basis $b_1,\ldots,b_t$, with $b_r$ sent to $b_{r+1}$ for $r<t$ and $b_t$ sent to zero. Its initial and final events select all positions except the last and except the first, respectively. For $t=1$ both are zero. A disjoint sum of shift chains is a partial permutation and is represented by \eqref{eq:partial} exactly by Lemma~\ref{lem:partial}.

Fix an admissible field or $\R$. For cutoff $k$ and positive integer scale $m$, use in $E_j$ the following number of chains of length $t$:
\begin{equation}\label{eq:count}
 n_{jt}=\lfloor m v_j \rho^{k-t}\rfloor,\qquad 1\le t\le k .
\end{equation}
Use the indicated shifts $T_j$. In the sum of chains of a fixed length, identify the space with a tensor product of the multiplicity space of dimension $n_{jt}$ and the $t$-position space of the chain. For every $e$ leaving $j$ put approximating signs for its coefficient system on the multiplicity space, tensored with the identity on the position space. On the complement of $E_j$ use an independent approximating tuple in that dimension, omitting a zero-dimensional complement. We can choose these sizes by Lemma~\ref{lem:arbitrary}.

All coefficient systems are now defined on the entire ambient space. Their generators commute exactly with $T_j$, its transpose, $E_j$ and $Q_j$. They are symmetric signs. The distinguished event $B_e$ is coordinate and selects whole chains within each multiplicity space. Different systems need not agree on a decomposition of those multiplicity spaces into joint eigenspaces. For fixed $k$, as $m\to\infty$, every equation in their individual systems costs $o(m)$, by summing across finitely many lengths and copies. The selected multiplicity at length $t$ is
\[
                  p_e m v_j \rho^{k-t}+o(m).
\]

On $C_e=B_e Q_j$ the selected chains have lost their first positions. The nonempty shortened chains arriving at $i$ of length $1\le t<k$ consequently number
\begin{align*}
  \sum_{e:j\to i} p_e m v_j\rho^{k-t-1}+o(m)
   &= m (A v)_i\rho^{k-t-1}+o(m)\\
   &= m v_i \rho^{k-t}+o(m).
\end{align*}
This agrees with \eqref{eq:count} up to $o(m)$. In this count repeated uses of a source chain for different arrows are counted separately. Each arrow has its own partial map. No equation forces different arrows to be restrictions of one injective map on their common source space.

Match whole shortened chains in order to chains of the same length at the target, as many as possible, with disjoint targets for the different arrows. The unmatched positions for lengths below $k$ number $o(m)$ for fixed $k$. Use matched target coordinates for $R_e$. A partial permutation defined by the matching and zero elsewhere intertwines the shifts exactly, because both shifts kill the last position of each matched chain. Extending the matching to a permutation and restricting by $C_e$ changes it by rank $o(m)$. The support, product, and intertwining equations thus have rank errors $o(m)$. Reversals agree with transposes, hence have the same costs.

The remaining defect is the partition shortfall from chains of length $k$, at most $km$ positions in total, since $\sum v_i=1$. The ambient dimension satisfies
\[
                  D=\sum_{j,t}t n_{jt}\ \ge\ m\rho^{k-1}-d.
\]
For each $k$ take $m$ large enough that the residuals are bounded by $km+m$, with $D$ tending to infinity. Then $\eta/D$ tends to zero as $k\to\infty$ because $\rho>1$. The $E_i$ are coordinate projections, as required. This proves Theorem~\ref{thm:eigen}.

\begin{ex}[The two-chain recurrence]\label{ex:golden}
Take
\[
 A=\begin{pmatrix}2&1\\1&1\end{pmatrix}.
\]
Its eigenvalues are $(3\pm\sqrt5)/2$. The normalized expanding eigenvector is $(u,1-u)$, where $u=(\sqrt5-1)/2$. Only coefficient systems for $1$ occur, so each arrow simply takes a copy of the image of its shift. Even here no positive-dimensional exact solution of all equations can exist, since it would have an event of rank $uD$. The approximations and the finite penalty used later are essential.
\end{ex}

\section{Real algebraic closure}\label{sec:closure}

We now use the freedom to choose both the positive matrix and its coefficient systems. The critical spectral constraint is absolute. The unwanted eigenvalues must have moduli less than one, even if their ratios to the principal eigenvalue are already small.

\begin{lem}[Choice of a multiplication matrix]\label{lem:basis}
Let $K\subseteq\R$ be a subfield and $L=K(\beta)\subseteq\R$ a finite extension of degree $d>1$. There is a basis $b_1,\ldots,b_d$ of $L$ over $K$ consisting of positive real numbers and an element $u\in L$ such that the matrix defined by
\begin{equation}\label{eq:mult}
                    u b_i=\sum_{j=1}^d A_{ij} b_j
\end{equation}
has strictly positive entries. It has simple eigenvalue $u>1$ and every other eigenvalue has modulus less than one. Its expanding right eigenvector is proportional to $(b_1,\ldots,b_d)^{\mathsf T}$.
\end{lem}

\begin{proof}
All embeddings here fix $K$. The $d$ images of $\beta$ under embeddings into $\C$ are distinct, since the extension is separable. Write $r$ for the number of real embeddings, with the inclusion first, and $s$ for the number of conjugate pairs of nonreal embeddings. The map given by one embedding for each real root and one for each nonreal pair gives
\[
                 L\longrightarrow W=\R^r\times\C^s .
\]
The images of the powers $1,\beta,\ldots,\beta^{d-1}$ are linearly independent over $\R$ in this $d$-dimensional real vector space. Indeed a real polynomial of degree less than $d$ vanishing on the selected roots would also vanish on their conjugates, hence be zero. The image of $L$ is therefore dense in $W$, by approximating coordinates in this basis by rational numbers. Multiplication in $W$ is componentwise and the displayed map is a ring homomorphism.

Let $e=(1,0,\ldots,0)\in W$. In the affine hyperplane of first coordinate one choose the vertices of a nondegenerate simplex with $e$ in its relative interior. They form a real basis of $W$ in which $e$ has strictly positive coordinates. For example take $e+u_j$ for a basis of the first-coordinate-zero subspace and also $e-\sum_j u_j$. Perturb the vertices slightly into the image of $L$. Linear independence, positivity of their first coordinates and positivity of the coordinates of $e$ are open conditions by continuity of matrix inversion. Call the resulting elements $b_i$. They are a $K$-basis, and in $W$ we have
\[
                        e=\sum_j c_j b_j,\qquad c_j>0.
\]
The $c_j$ are real and need not lie in $K$.

Multiplication by $2e$ sends $b_i$ to $2 b_i^{(1)}e$ where the superscript denotes first coordinate. Its matrix in the row convention \eqref{eq:mult} thus has strictly positive entries $2b_i^{(1)}c_j$. Choose $u\in L$ with image sufficiently close to $2e$ in $W$. Positivity persists and we may require the first coordinate to be greater than one and the moduli of all other coordinates to be less than one. The matrix of multiplication by $u$ in \eqref{eq:mult} has entries in $K$ since $b_i$ are a $K$-basis. Its eigenvalues are the coordinates of $u$ and the conjugates of nonreal coordinates, by the real block form of multiplication on $W$. Its first eigenvalue is simple. Taking the first coordinate in \eqref{eq:mult} verifies the claimed right eigenvector with the chosen row convention.
\end{proof}

\begin{thm}\label{thm:rc}
The ordered subfield $\cK$ of $\R$ is real closed.
\end{thm}
\begin{proof}
Let $\beta$ be real algebraic over $\cK$. If $d=[\cK(\beta):\cK]>1$, apply Lemma~\ref{lem:basis} with $K=\cK$. By Theorem~\ref{thm:eigen} all entries
\[
                   v_i=\frac{b_i}{\sum_j b_j}
\]
belong to $\cS$. Write $\beta=\sum_i a_i b_i$ and $1=\sum_i h_i b_i$ with coefficients in $\cK$. Dividing the two expressions after the common normalization gives
\[
                        \beta=\frac{\sum_i a_i v_i}{\sum_i h_i v_i}\in\cK ,
\]
since the denominator equals $1/\sum_j b_j$. This contradicts $d>1$. Thus every real element algebraic over $\cK$ already lies there. For completeness, if a complex number is algebraic over $\cK$, so is its complex conjugate and hence so are its real and imaginary parts. These belong to $\cK$ by the result just proved. Consequently $\cK(\sqrt{-1})$ is algebraically closed, by the fundamental theorem of algebra and transitivity of algebraicity. As $\cK$ is ordered it is real closed.
\end{proof}

\subsection{Finite construction versus closure}

There is no circular choice of a system for $\beta$ in this proof. Even for $\beta$ outside the initial field, a multiplication table in a basis over the initial field has entries in that field. Every coefficient requires finitely many systems already available by \eqref{eq:field}. Controlling the new eigenvector and taking a quotient use only finitely many more equations.

More explicitly, for a given real algebraic number with an isolating interval one can start over $\Q$. Represent the powers of the number modulo its minimal polynomial. The search in Lemma~\ref{lem:basis} can enumerate rational combinations of these powers and check strict conditions by algebraic root isolation. All the tests accept on open neighborhoods of the exhibited choices. No equality of unrelated transcendental numbers has to be decided. The linear constant in Lemma~\ref{lem:num} can also be bounded using strict certified eigenvalue inequalities and an eigenbasis of multiplication, which here is diagonalizable over $\C$. The graph stage in Sections~\ref{sec:graphs}--\ref{sec:penalty} will require only an integer upper estimate for the resulting constant.

\begin{ex}[A field with nonreal embeddings]
Let $\beta=\sqrt[3]{2}$ and use the ordered spanning list $1,\beta,\beta^2$. The other two embeddings of $\beta$ are $\omega\beta,\omega^2\beta$ with $\omega^3=1$, $\omega\ne1$. The element
\[
                     u=1+\beta+\beta^2
\]
has real value greater than one and other images of modulus less than one. Indeed $(\beta-1)u=1$, and the squared modulus of $\omega\beta-1$ is $1+\beta+\beta^2>1$. The multiplication matrix is
\[
                      \begin{pmatrix}
                       1&1&1\\
                       2&1&1\\
                       2&2&1
                      \end{pmatrix}.
\]
Its positive eigenvector gives the normalized tuple of powers. Dividing the coordinate for $1$ by that for $\beta$ directly controls $2^{-1/3}$. Here the matrix entries are integers. In a general finite extension of $\cK$ they need not be rational, which is why the restriction step for arbitrary controlled coefficients is useful.
\end{ex}

\section{Shortening and splitting chains}\label{sec:series}

We give a second closure operation which supplies transcendental values. For integers $b\ge2$ and $c>b$ define
\begin{equation}\label{eq:gdef}
             g_{b,c}(z)=\sum_{i\ge0} c^{-i}z^{b^i},
                   \qquad |z|<1.
\end{equation}
We will prove a little more than is required for \eqref{eq:mahlerfield}.

\begin{thm}[Mahler transforms]\label{thm:mahler}
For every $z\in\cK$ with $|z|<1$, $g_{b,c}(z)$ belongs to $\cK$. For $0<z<1$ there is a system controlling
\begin{equation}\label{eq:theta}
                \theta=\left(1+\frac{g_{b,c}(z)}{z}\right)^{-1}.
\end{equation}
\end{thm}

In this section the coefficient $z$ will enter via restriction to images of powers. For $z$ transcendental this still gives equations over $\Z[1/2]$. We treat $z>0$ first. The function at zero is zero, and for negative $z$ we use $g_{b,c}(z)=-g_{b,c}(-z)$ if $b$ is odd and $g_{b,c}(z)=2z+g_{b,c}(-z)$ if $b$ is even.

\subsection{Power ranks under a partial map}

We isolate two facts that will be used for several different supports. If a matrix $A$ is supported on an event $P$, in the sense that $AP=PA=A$ up to rank $O(\eta)$, write $A^{[0]}=P$ and $A^{[h]}=A^h$ for positive $h$. The same convention applies to a sum of disjoint supports. Both outer support errors for $A^{[h]}$ are $O(\eta)$ uniformly in positive $h$ by using just the first or last factor.

\begin{lem}[Transport of powers]\label{lem:powers}
Suppose $W$ is a partial map from $P$ to $Q$ with residuals of rank $O(\eta)$ and $A,B$ are supported on $P,Q$ respectively. Suppose $BW=WA+O_{\rk}(\eta)$. Then
\[
               \rk B^{[h]}=\rk A^{[h]}+O((h+1)\eta)
               \qquad(h\ge0).
\]
The result holds for a rectangular $W$ with a reverse map in place of $W^*$ satisfying the same equations.
\end{lem}
\begin{proof}
At zero this is the endpoint comparison. For $h>0$ telescope to get $B^h W=W A^h+O_{\rk}(h\eta)$. Multiplication on the right by the reverse map recovers $B^h$ up to rank $O((h+1)\eta)$ on the left. This bounds its rank by that of $A^h$ plus the error. Multiplication instead on the left by the reverse map recovers $A^h$ on the right, yielding the opposite bound.
\end{proof}

If two matrix summands are supported on events with both mutual products of rank $O(\eta)$, then the power of their sum agrees with the sum of their powers to rank $O((h+1)\eta)$. For positive exponents this follows by induction, multiplying by the sum once at each step and using the outer support estimates to bound the two mixed terms. For exponent zero use the sum of the supports. Moreover the rank of the sum of the separate supported powers agrees with the sum of their ranks up to $O(\eta)$. To see the lower estimate, multiply their sum on the left by the block column of the events and on the right by the corresponding row. This recovers the block diagonal up to rank $O(\eta)$. Both statements hold for a fixed finite number of summands.

\begin{lem}[Exponent change]\label{lem:exponent}
Let $A$ be a partial map with final event $P$, to rank errors $O(\eta)$. For any fixed $l\ge1$ the matrix $A^lP$ is supported on $P$ and
\[
           \rk\big((A^l P)^{[h]}\big)
                   =\rk A^{lh+1}+O((h+1)\eta).
\]
\end{lem}
\begin{proof}
We have $PA=A+O_{\rk}(\eta)$. For positive $h$ serially removing the internal $P$ factors gives
\[
                (A^lP)^h=A^{lh}P+O_{\rk}(h\eta).
\]
At $h=0$ the two supported expressions are both $P$. The equation $P=AA^*+O_{\rk}(\eta)$ bounds the rank of $A^{lh}P$ by $\rk A^{lh+1}+O(\eta)$. Use $A^{lh}P A=A^{lh+1}+O_{\rk}(\eta)$ to reverse this inequality.
\end{proof}

\subsection{The finite presentation}

Use a partition $F,E_1,\ldots,E_c$ of the identity. On $F$ take a partial map $T$ with both endpoints contained in $F$, and write $Q$ for its final event. On $E_j$ take a partial map $S_j$ with final event $R_j$ and both endpoints in $E_j$. Put $S=S_1$ and $R=R_1$. Require all the indicated supports in both orders. In addition impose the following relations and their reversals.
\begin{enumerate}
\item For $2\le j\le c$ use a partial map $V_j$ from $E_1$ onto $E_j$ with $S_jV_j=V_j S$.
\item Use a system for $z\in\cS$, with distinguished event $B$. Make every generator commute with $F,T,Q$. Force an event $C$ equal to $BF$. Use a partial map $W$ from $Q$ onto $C$ with
\begin{equation}\label{eq:geometric}
                     (TC)W=W(TQ).
\end{equation}
\item Use a partial map $U$ from $F+R$ onto $\sum_j E_j$ with
\begin{equation}\label{eq:powerarrow}
                   \left(\sum_j S_j\right) U=U(T+S^bR).
\end{equation}
\end{enumerate}

The distinguished event of the whole system is $F$. At level zero set $f(0)=\rk F$ and $a(0)=\rk E_1$. At positive levels use
\[
                  f(h)=\rk T^h,\qquad a(h)=\rk S^h.
\]

\begin{prop}\label{prop:geometric}
With residuals bounded in rank by $\eta$ and exact signs, one has
\begin{align}
             f(0)+c a(0)&=D+O(\eta),\label{eq:norm}\\
             f(h+1)&=z f(h)+O((h+1)\eta),\label{eq:geo}\\
             c a(h)&=f(h)+a(bh+1)+O((h+1)\eta).\label{eq:lacunary}
\end{align}
\end{prop}
\begin{proof}
Apply Lemma~\ref{lem:powers} to the $V_j$ to compare all the $S_j$ at every level. At level zero the partition and Lemma~\ref{lem:blocks} give \eqref{eq:norm}. For \eqref{eq:geo}, the power ranks of $TQ$ are $f(h+1)+O((h+1)\eta)$ by Lemma~\ref{lem:exponent}. We check the other endpoint of \eqref{eq:geometric} carefully. Since $B$ commutes up to rank $O(\eta)$ with $T,F$, the matrix $TC$ is supported on $C$ to this precision. As in Lemma~\ref{lem:incoming}, $CTC=TC+O_{\rk}(\eta)$ gives
\[
                    (TC)^h=T^h C+O_{\rk}(h\eta)
                    \qquad(h\ge1).
\]
Move $B$ left and absorb $F$ by the support of $T$ to obtain $B T^h+O_{\rk}((h+1)\eta)$. At zero the expression is $C=BF+O_{\rk}(\eta)$. Apply Lemma~\ref{lem:restrict} on $\im T^h$ for $h>0$ and on $\im F$ at zero. The rank is $zf(h)+O((h+1)\eta)$. Transport across $W$ proves \eqref{eq:geo}.

For \eqref{eq:lacunary} transport across $U$. The sum of the power ranks on the target is $c a(h)+O((h+1)\eta)$ by the disjoint support rule and the $V_j$. The source gives one contribution $f(h)$ and one from $S^bR$ on $R$. The latter is $a(bh+1)+O((h+1)\eta)$ by Lemma~\ref{lem:exponent}. This includes $h=0$, where the source rank is $\rk F+\rk R+O(\eta)$.
\end{proof}

\subsection{Summation with growing exponents}

Iteration of \eqref{eq:geo} gives
\[
                    f(h)=z^h f(0)+O((h+1)\eta),
\]
because $0<z<1$ and $\sum_{l=0}^{h-1} z^{h-1-l}(l+1)\le h/(1-z)$. The recurrence $h_{i+1}=b h_i+1$ starting at zero gives $h_i=(b^i-1)/(b-1)$. Thus \eqref{eq:lacunary} yields
\begin{equation}\label{eq:temp}
  c a(0)=\sum_{i\ge0} c^{-i} z^{(b^i-1)/(b-1)} f(0)+O(\eta).
\end{equation}
Indeed the terminal term after $n$ iterations has magnitude at most $c^{1-n}D$, and $\sum c^{-i}(h_i+1)<\infty$ since $c>b$.

To obtain exactly \eqref{eq:theta} for general $b$, use the entire construction with the geometric coefficient $z^{b-1}$ in place of $z$. This is a controlled number by Proposition~\ref{prop:prod}. The exponents in \eqref{eq:temp} then give
\[
             c a(0)=\frac{g_{b,c}(z)}{z}\, f(0)+O(\eta).
\]
Together with \eqref{eq:norm} this implies
\[
                  |f(0)-D\theta|\le C_{b,c,z}\eta.
\]
The coefficient $1+g_{b,c}(z)/z$ divided out here is at least one. The errors are controlled before taking any limits in dimension. In particular the summation does not require an estimate on how quickly the approximate models grow.

\subsection{Realization by finite chains}

We verify the second condition of Definition~\ref{def:control} for the geometric coefficient $w=z^{b-1}$. For a vector of chain multiplicities $X$ write $[t]$ for one chain of length $t$, $[0]=0$, and extend this notation by formal addition and nonnegative scalar multiplication. Define a linear operation on finite multiplicity vectors by
\begin{equation}\label{eq:split}
                 L_b[t]=\sum_{j=1}^b
                  \left[\left\lfloor\frac{t-1+b-j}{b}\right\rfloor\right],
                      \qquad t\ge1.
\end{equation}
After removing the first position of a chain, the remaining $t-1$ positions split by their residue classes under a forward shift by $b$ steps. Formula~\eqref{eq:split} records the lengths of these chains, since the positions numbered $j,j+b,\ldots$ in the shortened chain stop at $t-1$. This operation strictly lowers every positive length when it does not kill the chain.

Fix an integer cutoff $k$. Use real multiplicity vectors
\[
             X=\sum_{t=1}^k w^{t-1}[t],\qquad
             Y=\sum_{j\ge0} c^{-j-1} L_b^j X .
\]
The second sum is finite. Nonnegativity and the identity
\[
                           cY=X+L_b Y
\]
are immediate. For an integer $m$ multiply both vectors by $m$ and take integer parts entrywise. Put these rounded chains of $X$ on $F$ and identical copies of the rounded chains of $Y$ on all $E_j$. Equip them with shifts. Choose the $V_j$ by identical identifications. The relation $cY=X+L_bY$ ensures a matching by length for $U$ up to a bounded number of positions for fixed $k$ as $m$ increases. Indeed each rounded coefficient differs by less than one from its target and $L_b$ is a fixed finite matrix on lengths through $k$. Its inputs on $R$ correspond to exactly the shortened residue chains, including their terminal positions. Matching these to the target shifts gives \eqref{eq:powerarrow} up to rank $O_k(1)$ by Lemma~\ref{lem:partial}.

For the coefficient system of $w$, use multiplicity-space approximations for each length of the $F$ chains and independent approximations outside $F$ as in Theorem~\ref{thm:eigen}. They commute with the shifts and all their position projections. On $C=BF$ at length $t$ there are
\[
                            m w^t+o(m)
\]
selected chains for fixed $k$. On $Q$ with operator $TQ$, the number of chains of length $t<k$ is $\lfloor m w^t\rfloor$ by shortening the original chains once. There are none of length $k$. Match the two lists for $t<k$ in order to implement $W$. The unmatched positions have total size at most
\[
                      k m w^k+o(m)
\]
for fixed $k$. The discrepancy at the longest length is the only one which can have nonzero limiting proportion for a fixed cutoff. All relations and reversals therefore have rank errors $O(k m w^k)+o_k(m)$, with the first constant independent of $k$. This last assertion follows because each unmatched position costs a bounded rank in a fixed finite list of products, and the only $k$-dependent rounding estimates are in $o_k(m)$.

The ambient dimension is at least $m$ from the first length alone. For each $k$ let $m$ be sufficiently large for the relative contribution of the terms $o_k(m)$ to be at most $1/k$. Since $k w^k\to0$, the resulting models satisfy the approximation requirement. The signs are symmetric and $F$ is coordinate. We have proved \eqref{eq:theta}. Finally
\[
                  g_{b,c}(z)=z\left(\theta^{-1}-1\right)
\]
belongs to $\cK$. This completes Theorem~\ref{thm:mahler}.

\begin{remark}[Why a full-space coefficient system is allowed]
The subspaces used to compare powers of $T$ need not be supplied by extra variables. The system for $w$ has a single distinguished event $B$ on the entire space. Its action on the complementary coordinates to $F$ contributes to satisfying the coefficient equations, but none of those coordinates appears in the event $C$. Inside $F$ the forward construction makes $B$ constant along each selected chain. In a general tuple, the near commutators are sufficient for restriction, without requiring the chain decomposition to exist there.
\end{remark}

\section{Independent special values}\label{sec:indep}

The proof so far gives a field closed under particular power series. We next show that its transcendence degree is infinite. We include the function argument to distinguish the independence statement from merely having infinitely many transcendental values.

\begin{prop}\label{prop:ind}
Fix integers $b\ge2$ and distinct $c_1,\ldots,c_s>b$. Then the series $g_{b,c_j}$ are algebraically independent over $\C(z)$. For any algebraic number $\alpha$ with $0<|\alpha|<1$, their values at $\alpha$ are algebraically independent over $\Q$.
\end{prop}

\begin{proof}
Write $g_j=g_{b,c_j}$. If the functions satisfied a relation, after clearing denominators one could write it
\[
                     \sum_{t=0}^m z^t P_t(g_1,\ldots,g_s)=0
\]
with at least one nonzero $P_t$ over $\C$. Let $r$ be the maximum total degree of the $P_t$. It must be positive, since the powers of $z$ alone are linearly independent over the constants. Choose $t_0$ such that $P_{t_0}$ has a nonzero homogeneous part $H$ of degree $r$.

For $i_1<\dots<i_r$ with $i_1\ge2$ and $b^{i_1-2}>m$, consider the coefficient at exponent
\[
                        t_0+b^{i_1}+\cdots+b^{i_r}.
\]
A sum of at most $r$ powers of $b$, with repetitions, has base-$b$ digit sum at most $r$. Each carry decreases the digit sum by $b-1$. If $t<t_0$, subtracting $t$ from the displayed exponent leaves a positive extra integer below the lowest displayed power, so the digit sum exceeds $r$. If $t>t_0$, subtraction borrows from $b^{i_1}$. The number $b^{i_1}-(t-t_0)$ has at least two nonzero digits below position $i_1$, by our choice of the gap. All $r-1$ higher digits remain. Again the digit sum exceeds $r$. For $t=t_0$ exactly $r$ powers are required and no carry is possible. They must be the displayed powers in some order.

Let $B$ be the symmetric multilinear form obtained by polarizing $H$, so that $H(v)=B(v,\ldots,v)$. The coefficient in question is
\[
                    r!\,B(v_{i_1},\ldots,v_{i_r}),
             \qquad v_i=(c_1^{-i},\ldots,c_s^{-i}).
\]
This follows by writing the vector of series as $\sum_i v_i z^{b^i}$ and using the coefficient description. In any block of $s$ consecutive indices, the vectors $v_i$ form a basis. After factoring a nonzero scalar from each column, the matrix of the vectors is a Vandermonde matrix on the distinct $c_j^{-1}$. Choose $r$ consecutive disjoint such blocks in increasing order sufficiently far out, and vary the $j$th index in its own block. The vanishing of the coefficient forces $B$ to vanish on a product of bases, so $B=0$, a contradiction.

For the passage to values we use Nishioka's theorem \cite{Nishioka} in the formulation of Adamczewski and Faverjon \cite[Theorem 1]{AF}. For power series with algebraic coefficients in a linear Mahler system
\[
                        f(z)=A(z) f(z^b)
\]
with $A$ invertible over $\ov\Q(z)$, the transcendence degree over $\ov\Q$ of the values at a regular nonzero algebraic point in the open disk equals the transcendence degree of the functions over $\ov\Q(z)$. Here the functions are analytic in the disk. Regularity means that $A$ is defined and invertible along the entire forward orbit.

Apply this with $f=(1,g_1,\ldots,g_s)^{\mathsf T}$. The equations are
\[
                     g_j(z)=z+c_j^{-1}g_j(z^b).
\]
The corresponding triangular matrix has polynomial entries and constant determinant $\prod_j c_j^{-1}\ne0$. All forward iterates of $\alpha$ are regular. The transcendence degree of the functions is $s$ by the first part, hence so is that of the values. Omitting the constant one has no effect.
\end{proof}

\begin{cor}\label{cor:ind}
The field $\cK$ contains the real algebraic closure of \eqref{eq:mahlerfield} inside $\R$. Its transcendence degree over $\Q$ is countably infinite.
\end{cor}
\begin{proof}
Take $b=2$, $\alpha=1/2$ and arbitrarily many distinct $c\ge3$. Apply Theorems~\ref{thm:mahler} and~\ref{thm:rc} and Proposition~\ref{prop:ind}. Countability gives the upper bound.
\end{proof}

\subsection{An explicit sequence of distinguished events}

One can take the events of Theorem~\ref{thm:mahler} for the parameters of Corollary~\ref{cor:ind}. Their controlled fractions are
\[
              \theta_c=\left(1+2\sum_{i\ge0}c^{-i}2^{-2^i}\right)^{-1}.
\]
Each change of coordinate is rationally invertible on these nonzero inputs, so the fractions themselves are algebraically independent. The first bound of Definition~\ref{def:control} excludes exact positive-dimensional matrix solutions of any of the individual systems over any admissible field. Indeed exactness would make $\theta_c D$ an integer. This argument takes place in the real numbers even when the matrix entries have positive characteristic.

In this rational-coefficient example there is a simpler way to implement \eqref{eq:geo}. Partition $F$ into two parts and identify each part with $Q$ by a partial map intertwining $TQ$ with the shift on that part. Using a block row of the two maps gives $f(h)=2f(h+1)+O((h+1)\eta)$. For the forward models use $2^{k-t}$ chains of length $t$ on $F$. For $t<k$ these occur with twice the multiplicity of the chains of length $t+1$. Match all but the longest chain and use the finite sum $Y$ above with denominators cleared by a common multiple. This direct case illustrates the additional flexibility coming from a general coefficient system.

\section{Graph parameters and the equal-rank problem}\label{sec:graphs}

We now pass from rank estimates to graphs. The next sections do not require the particular systems just constructed. The linear dependence of the error on the defect, and the symmetric approximations, will suffice.

\subsection{Two models of a packing}

Let $H$ be a finite nonempty simple graph and let $D$ be a positive integer. We allow either of the following assignments of matrices $P_i$ on a common $D$-dimensional space.
\begin{enumerate}
\item In the orthogonal model the field is $\R$ or $\C$ and $P_i$ are orthogonal projections for the usual inner product.
\item In the algebraic model the field $k$ is arbitrary and $P_i$ are idempotents with no adjoint condition.
\end{enumerate}
In both cases require
\[
                      P_iP_j=P_jP_i=0 \qquad (ij\in E(H)).
\]
Call the assignment a packing. We write
\[
 \begin{split}
 s(H)&=\sup\left\{D^{-1}\sum_i\rk P_i : (P_i)\text{ a packing}\right\},\\
 u(H)&=\inf\{D/r:(P_i)\text{ a packing},\
                        \rk P_i=r>0\text{ for all }i\}.
 \end{split}
\]
The notation suppresses the model, which will always be fixed when using an identity between these quantities. Zero ranks are permitted in $s$, while a packing for $u$ must have positive common rank. The orthogonal $s$ is the projective packing number and the orthogonal $u$ is the projective rank over the chosen field. We recall the relation of $u$ to the fractional Haemers bound in the other model.

A block fitting matrix for $G$ over $k$ at block size $r$ has rows and columns partitioned into groups of size $r$ indexed by the vertices of $G$. Each diagonal block equals $I_r$. For distinct nonadjacent vertices both cross blocks vanish. No symmetry is required. The fractional Haemers bound is
\[
                  \cH_f(G;k)=\inf_{r,M}\frac{\rk M}{r}
\]
over positive integer $r$ and such matrices. This convention is the one in \cite{BC}.

\begin{lem}\label{lem:fitting}
In the algebraic model over $k$, $u(H)=\cH_f(\ov H;k)$. Existence of an optimal finite-dimensional assignment is equivalent to existence of an attaining block fitting matrix.
\end{lem}
\begin{proof}
Write a rank-$r$ idempotent as $P_i=U_iV_i$ where $U_i$ maps $k^r$ isomorphically onto its image and $V_i$ is the coordinate map after applying $P_i$. Thus $V_i U_i=I_r$. An edge gives $V_iU_j=0$ in both orders, by multiplying $P_iP_j=0$ on the left by $V_i$ and on the right by $U_j$. Stacking the $V_i$ in a column and the $U_j$ in a row gives a fitting matrix for $\ov H$ of rank at most $D$. Conversely factor a fitting matrix of rank $D$ through $k^D$. Taking the indicated row and column blocks gives maps with the same identities and hence a packing by $U_iV_i$. At an optimum any decrease of rank in the first construction would improve the ratio, so both implications preserve attainment.
\end{proof}

In the orthogonal model the same factorization can use isometries $U_i$ and $V_i=U_i^*$ with $*$ here denoting the Hilbert space adjoint. In particular an algebraic packing is a less constrained object over $\R$ or $\C$. Equality of the numerical results in the examples will require matching estimates on both sides.

\subsection{From arbitrary ranks to equal ranks}

The next construction implements subtraction of the packing supremum from an integer. It is useful to retain the dependence on the number of layers for the proof.

\begin{thm}[Layer construction]\label{thm:layer}
Let $H$ have $n\ge1$ vertices and let $L\ge n$. Form $H^\sharp$ with a clique of $L$ anchor vertices and the $nL$ positions $(i,l)$ for $i\in V(H)$ and $1\le l\le L$. Use these additional edges.
\begin{itemize}
\item Join $(i,l)$ to every anchor except anchor $l$.
\item The positions at layer $l$ induce $H$.
\item Positions in different layers are adjacent precisely when their first indices are different.
\end{itemize}
In either model separately,
\begin{equation}\label{eq:layer}
                         u(H^\sharp)=L+n-s(H).
\end{equation}
If finite-dimensional equality holds in the infimum on the left, then the supremum on the right is attained in dimension equal to the common rank of that assignment. Conversely an attaining packing on the right gives equality on the left.
\end{thm}

\begin{proof}[The upper estimate]
Use a packing of $H$ in dimension $m$ with ranks $r_i$. Assign $L$ copies of the $m$-space to the anchors in a direct sum. Add one private summand of dimension $m-r_i$ for each first index $i$. At $(i,l)$ use the original idempotent of vertex $i$ in layer $l$, together with identity on its private summand and zero elsewhere. It has rank $m$. All edges satisfy the required products, since different first indices have disjoint private summands and a layer uses its own copy of the original packing. In the orthogonal case use orthogonal direct sums. The cost is
\[
                        L+n-\frac1m\sum_i r_i .
\]
Taking the infimum over these constructions proves the upper estimate and the converse attainment assertion.
\end{proof}

For the other direction take a packing of $H^\sharp$ of common rank $m$ in dimension $Lm+f$. The anchor idempotents annihilate one another and sum to an idempotent of rank $Lm$. Their images give summands $A_l$ of dimension $m$ and the complementary idempotent gives a summand $F$ of dimension $f$. A position $(i,l)$ has image in $A_l\oplus F$ and kills all other anchor summands. This uses both product directions on anchor edges.

\begin{proof}[Lower estimate in the orthogonal model]
Project the position spaces onto $F$. For any set of positions with distinct first indices and distinct layers these projections are mutually orthogonal, because the original spaces are orthogonal and their anchor components already are. Label the first indices by $1,\ldots,n$. In a fixed residue class of $l-i$ modulo $L$ there is one position per index and all layers are distinct since $L\ge n$. Thus the sum of projected dimensions over all $nL$ positions is at most $Lf$. Intersecting each position space with its own anchor loses exactly its projected dimension. In some layer the remaining dimensions sum to at least $nm-f$. Orthogonal projections onto the remaining spaces inside that anchor form a packing of $H$ in dimension $m$. Hence $s(H)\ge n-f/m$, as needed. If the original cost realizes equality in \eqref{eq:layer}, this packing attains the supremum.
\end{proof}

For a general field neither orthogonal intersection nor positivity is available. We need to manage restrictions of the encoder columns and decoder rows separately. The following matrix statement supplies the requisite loss bound.

\begin{lem}[Elimination in a rectangular array]\label{lem:array}
Let $M$ have row and column groups indexed by $(i,l)$ as above, with the block from $(i,l)$ to $(j,k)$ zero whenever $i\ne j$ and $l\ne k$. Assume $\rk M\le f$. In each column group one can restrict the input coordinates to a subspace, and in each row group one can restrict the space of row combinations to a subspace, so that all resulting entries are zero and the total of all codimensions is at most $Lf$.
\end{lem}
\begin{proof}
Keep all row coordinates at first. If the row space contains a nonzero subspace $T$ supported on the column groups with a single first index $i$, restrict the inputs in each $(i,k)$ to the common kernel of the restrictions of the rows in $T$ to that group. The codimension in any one group is at most $\dim T$, hence the sum is at most $L\dim T$. In the new matrix the row space is the image of the preceding row space by restriction, whose kernel contains $T$. Thus the rank drops by at least $\dim T$. Changing column bases within groups preserves the zero pattern. Repeat until no such nonzero subspace exists. Termination follows from strict rank decrease. If the final rank is $r$, the total column cost is at most $L(f-r)$.

Fix $i$ and delete the remaining columns with first index $i$ temporarily. This deletion is injective on the row space by the stopping rule. After deletion the rows from $(i,l)$ can be supported only in columns with layer $l$. The subspaces of rows from the different layers for this $i$ therefore add directly. Their ranks before deletion are the same as after deletion, and sum to at most $r$. In each row group take the kernel of the full row-combination map in the remaining matrix, restoring the temporarily deleted columns. This costs at most $r$ per first index, or $nr$ in total. All entries vanish on the retained spaces. The total loss is at most
\[
                         L(f-r)+nr\le Lf .
\]
\end{proof}

\begin{proof}[Lower estimate in the algebraic model]
Factor each position idempotent as $U_{i,l} V_{i,l}$ as in Lemma~\ref{lem:fitting}. The maps factor through the indicated anchor plus $F$ in the following sense. The columns of $U_{i,l}$ take values there and $V_{i,l}$ vanishes on all other anchors. Use superscripts to denote the components and restrictions. The matrix of blocks
\[
                      M_{(i,l),(j,k)}=V_{i,l}^F U_{j,k}^F
\]
has rank at most $f$ by factorization through $F$. When $i\ne j$ and $l\ne k$ the full product vanishes by the cross-layer edge. The anchor contribution is zero too, so the required zero pattern holds.

Apply Lemma~\ref{lem:array}. At one position let the retained input have dimension $m-a$ and the retained decoder have dimension $m-b$. The full pairing is the standard evaluation pairing by $V_{i,l}U_{i,l}=I_m$. On the two restricted subspaces its rank is at least $m-a-b$, since restriction of inputs and restriction of rows lower rank by at most the two codimensions. The pairing on those subspaces now factors entirely through $A_l$. Choose a nonsingular minor of size the restricted rank, and change bases on the two resulting subspaces so the pairing matrix becomes identity. If the rank is zero use the zero idempotent.

At every edge inside the layer, the full cross pairings and the restricted pairings through $F$ both vanish, so the retained pairings through $A_l$ vanish. The new encoder and decoder products thus form a packing of $H$ inside each anchor. The total rank over all layers is at least $nLm-Lf$. Some layer has sum at least $nm-f$, giving $s(H)\ge n-f/m$. The same equality argument proves the attainment assertion. This finishes Theorem~\ref{thm:layer}.
\end{proof}

\begin{remark}
In both lower estimates the recovered packing may have some zero ranks. Allowing zero events is essential for this reduction. The elimination bound also explains the condition $L\ge n$: the row cost uses the number of first indices while the column cost uses the number of layers.
\end{remark}

\section{Encoding polynomial equations by partitions}\label{sec:encode}

An event presentation has finitely many event names, finitely many lists of distinct names called partitions, and finitely many pairs of distinct names called conflicts. An algebraic solution assigns idempotents. Within each list they sum to the identity and annihilate one another in both orders. Conflicting events also annihilate one another in both orders. An event may occur in several lists. We arrange for every event to occur in a list. Singletons are allowed. All auxiliary names can be taken fresh, so repeating a value does not require repeating a name within one list.

We first work exactly in arbitrary unital associative $\Z[1/2]$-algebras. The adjective exact here concerns algebra identities and does not require any finite-dimensional exact matrix solution. In particular it will apply to a quotient of a product of matrix algebras in Section~\ref{sec:penalty}.

\begin{thm}[Encoding]\label{thm:encoding}
For any finite sign system with reversals there is an event presentation with a named binary partition for each original sign, having the following properties.
\begin{enumerate}
\item In any solution over a unital $\Z[1/2]$-algebra the differences of the binary parts satisfy the original sign equations. The distinguished event is precisely the corresponding positive part.
\item Any solution of the sign equations gives an event solution in matrices of a fixed finite order over the algebra. The original positive parts are repeated diagonally.
\item If the algebra has an involution fixing scalars and the signs are self-adjoint, the lifted events can all be self-adjoint for the transposed involution on the matrix algebra.
\end{enumerate}
The presentation can also be required to imply $1=0$ in characteristic two by relations on idempotents, with all three assertions still valid.
\end{thm}

We give the proof in stages. The last requirement will be addressed in Section~\ref{sec:two}. The first assertion must hold in the universal algebra defined by the event relations. Checking it only on exact matrices of all sizes would be insufficient for our linear error estimate.

\subsection{Binary and joint events}

A binary partition $(p_+,p_-)$ gives the sign $x=p_+-p_-$, with $x^2=1$. Conversely the events of a sign are $(1\pm x)/2$. To identify two signs, put conflicts between their opposite parts. In fact if $p$ is one positive part and $q$ the other, then $p(1-q)=0$ and $(1-p)q=0$ imply $p=pq=q$. Negation exchanges the parts. To force zero, conflict with a fresh singleton partition. Thus one can also force a sign to be the constant $1$.

To impose commutation of a list of signs, use an assignment partition with one event for each assignment of binary signs to the list. Put conflicts between each assignment event and the inconsistent binary events. Some assignments may be forbidden by zero events. If $q_s$ denotes an assignment event, the sum of the $q_s$ with a specified value for one sign equals the corresponding binary event. Indeed multiply the sum of the assignment partition by that binary event and use the conflicts and its complement. Both product orders give the same equality. Hence all the signs commute, and products of their binary events are the specified joint events. Conversely for commuting signs their products of binary parts provide exactly such a partition. Enforcing a prescribed product of a commuting list is therefore possible by excluding inconsistent assignments. A subset of assignments can be read as a binary event by the same construction, adding conflicts with the two parts according to membership.

For a temporary enlargement of the language also permit conjugacies
\[
                              i j i=k
\]
of involutions. The letters represent sign names. Signed and constant targets use the identifications just described. We eliminate these extra relations in Section~\ref{sec:conj}.

\subsection{A pair of compressions for a signed word sum}

Fix one polynomial identity of the original presentation. Multiply by a power of two to clear denominators, expand and write the result as a sum of words each with an overall sign. Integer coefficients are handled by repetition. Double the sum, then pad with cancelling pairs $I,-I$ to reach $m=2^a$ terms, $a\ge1$. We can use the same $m$ for all the finitely many equations. Doubling is harmless since $2$ is invertible. Extend all words with constant positive letters to a common positive length. The overall sign of a word may be put on its first letter. Write the list as $w_s$ indexed by $s\in\F_2^a$. For these words
\[
                     w_s^{-1}=w_s^*
\]
when evaluated at involutions, since reversal fixes the scalar sign.

Introduce pairs of signs $Z_j,F_j$, $1\le j\le a$, commuting across different pairs and commuting with the original signs. Within each pair impose the conjugacy
\[
                         F_j Z_j F_j=-Z_j .
\]
The joint sectors $E_s$ for the $Z_j$ are indexed so the $j$th value is $(-1)^{s_j}$. Let $Q$ be the joint positive event of the $F_j$. The joint relations give
\begin{equation}\label{eq:flip}
 F^t E_s F^t=E_{s+t},\qquad
 F^t=\prod_{j=1}^a F_j^{t_j},\qquad
 Q=\frac1m\sum_{t\in\F_2^a} F^t .
\end{equation}
Indices here add modulo two, irrespective of the coefficient field. The following compressions are consequences in the algebra:
\begin{equation}\label{eq:compression}
                   Q E_s Q=Q/m,\qquad E_s Q E_s=E_s/m .
\end{equation}
For the first, the expressions are independent of $s$ by conjugation and sum to $Q$. For the second, every nontrivial shift takes the sector to a disjoint one, so only the identity term in \eqref{eq:flip} survives.

For each word position $l$ introduce a controlled sign $C_l$, with a joint partition with the $Z_j$. In sector $s$ force its value to agree with the signed letter $x_{s,l}$ of the word. Concretely put conflicts between the joint sector-and-sign event and the wrong part of the binary partition of this signed letter. As the letter commutes with $E_s$, the two sector parts for the control must equal $E_s$ times the corresponding parts for the letter. To check this, write the two control parts as $A_+,A_-$ with sum $E_s$. If $p$ is the positive letter event, then $A_+(1-p)=A_-p=0$, hence $E_s p=A_+$. The contrary part follows by subtraction. It follows that
\[
                C_l=\sum_s E_s x_{s,l},\qquad
                W=\prod_l C_l=\sum_s E_s w_s .
\]
Commutation is required with the sector signs. Letters in different positions of a word can be unrelated.

Start with the sign $2Q-1$ and conjugate successively by the controls in reverse order. The last sign is $2WQW^{-1}-1$. Impose a conflict between its positive part and $Q$. Multiplication on either side by the invertible $W$ or $W^{-1}$ gives the two equivalent equations
\[
                         QWQ=0,\qquad QW^{-1}Q=0 .
\]
All the $w_s$ commute with the auxiliary signs. Using \eqref{eq:compression}, the first equation gives
\[
                          \left(\sum_s w_s\right)Q=0.
\]
For any sector $E_t$ sandwich this equation between $E_t$ on both sides to get $(\sum_s w_s)E_t/m=0$. Sum over $t$. The prescribed word sum vanishes. The second equation gives the reversed sum by exactly the same argument. The step using $E_t Q E_t$ is important: compression to a single idempotent alone generally does not imply a whole-space identity.

\begin{prop}\label{prop:encode1}
With conjugacies temporarily allowed, the first three assertions of Theorem~\ref{thm:encoding} hold, with amplification factor $m$.
\end{prop}
\begin{proof}
The preceding calculation proves the implication to the original relations. Conversely use a matrix amplification with coordinates indexed by $\F_2^a$. Duplicate the original signs diagonally, let $Z_j$ be the diagonal $j$th sign, and let $F_j$ flip the $j$th bit. These give the specified conjugacies. Choose each control as the indicated direct sum of signed letters. Joint assignment partitions are obtained from products of commuting binary parts. The two word equations imply both zero compressions and hence the conflict. Use the same bit coordinates for every polynomial equation, taking new controls as needed.

For a self-adjoint input the bit signs and flips are self-adjoint. The controls are sums of products of commuting self-adjoint elements. Conjugation by a self-adjoint involution preserves self-adjointness. Every partition used so far comes from self-adjoint signs by addition, complementation and products of commuting factors. This proves the third assertion.
\end{proof}

\begin{ex}[A nonsymmetric word relation]
For the identity $xy-yx+z-1=0$ the words may be chosen as $xy$, $(-y)x$, $z\cdot1$, $(-1)\cdot1$ and then doubled. The compressed inverse list gives $yx-xy+z-1=0$. If just the first equation were specified, the second could be stronger. This example explains the convention on input systems: both word orders are explicitly required from the start.
\end{ex}

\section{Removing conjugacy relations}\label{sec:conj}

We spell out the two doubling steps of the conjugacy method of Slofstra \cite[Section 4]{Slofstra}. We retain the old partitions and conflicts, but replace every temporary conjugacy. Commuting triples of signs with product one are permitted from here on as shorthand for ordinary assignment partitions. For elements $g,h$ of an algebra write
\[
                   T(g,h)=\begin{pmatrix}0&g\\h&0\end{pmatrix}.
\]

\subsection{Making the conjugated signs commute}

For every sign $x$ in the current system add signs $y_x,z_x,w_x$, and use one common new sign $f$. Require
\begin{align}
 x&=y_x z_x=f w_x,\label{eq:splitx}\\
 y_x z_{x'}&=z_{x'} y_x\quad\text{for every }x,x',\qquad
 f w_x=w_x f,\label{eq:splitcomm}\\
 f y_x f&=z_x .\label{eq:splitconj}
\end{align}
All products in \eqref{eq:splitx} are commuting products and can be encoded by assignment constraints. Replace an original conjugacy $aba=c$ by
\begin{equation}\label{eq:splitconj2}
                          w_a y_b w_a=z_c .
\end{equation}
The remaining conjugacies \eqref{eq:splitconj} and \eqref{eq:splitconj2} now have commuting middle and target signs.

\begin{lem}
These replacements imply each former conjugacy. They admit a simultaneous extension on two copies of any former solution.
\end{lem}
\begin{proof}
Conjugate \eqref{eq:splitconj2} by $f$. By \eqref{eq:splitcomm} and \eqref{eq:splitconj}, the result is $w_a z_b w_a=y_c$. Multiplying the two identities and using $w_a^2=1$ gives $w_a b w_a=c$. Conjugation by $f$ leaves $c$ unchanged, since $c=f w_c$ and $f$ commutes with $w_c$. Hence $aba=c$.

Conversely duplicate all the old data diagonally and use
\[
 y_x=\diag(x,1),\quad z_x=\diag(1,x),\quad
 f=T(1,1),\quad w_x=T(x,x).
\]
The split equations follow by matrix multiplication. Also $w_a y_b w_a=\diag(1,aba)=z_c$ as required. These are self-adjoint signs for self-adjoint input.
\end{proof}

\subsection{Replacing one conjugacy by six triples}

Take any remaining relation $iji=k$ with $jk=kj$. Adjoin seven fresh signs $u_1,\ldots,u_7$ and six triples as follows:
\[
\begin{array}{lll}
(i,u_1,u_2),&(j,u_2,u_3),&(u_3,u_4,u_5),\\
(i,u_5,u_6),&(k,u_6,u_7),&(u_1,u_4,u_7).
\end{array}
\]
Require each triple to commute and have product one. Retain $jk=kj$.

\begin{lem}
The six triples imply $iji=k$ in every solution. All the conjugacies with commuting middle and target signs can be replaced simultaneously using one further doubling.
\end{lem}
\begin{proof}
Use the triples in succession to compute
\begin{align*}
 i j i
   &=(u_1u_2)(u_2u_3)(u_5u_6)
     =u_1u_3u_5u_6\\
   &=u_1u_4u_6=u_7u_6=k .
\end{align*}
For the extension duplicate $i,j,k$ and every other old element diagonally. For this relation use, in order,
\begin{align*}
 u_1&=T(i,i),& u_2&=T(1,1),\\
 u_3&=T(j,j),& u_4&=T(ji,ij),\\
 u_5&=\diag(jij,i),& u_6&=\diag(jk,1),\\
 u_7&=\diag(j,k).
\end{align*}
All seven are involutions, using $jk=kj$ for $u_6$. The products of the first two entries of the respective triples are
\begin{align*}
 \diag(i,i)u_1&=T(1,1)=u_2,\\
 \diag(j,j)u_2&=T(j,j)=u_3,\\
 u_3u_4&=\diag(jij,i)=u_5,\\
 \diag(i,i)u_5&=\diag(ijij,1)=\diag(kj,1)=u_6,\\
 \diag(k,k)u_6&=\diag(kjk,k)=u_7,\\
 u_1u_4&=\diag(j,iji)=u_7 .
\end{align*}
A product of two involutions that is itself an involution forces the factors to commute. All six triples are thus valid. Since the auxiliary signs are fresh for each relation, the same two copies work for all the relations at once. In the self-adjoint case the off-diagonal entries in $T(ji,ij)$ are each other's adjoints and all the new signs are self-adjoint.
\end{proof}

At this point only partitions and conflicts remain. The amplification so far is $4m$. At both doublings all former events, including the original readout, are copied diagonally. New assignment partitions are taken by the commuting-products rule. In particular the construction is compatible with an involution on an arbitrary algebra, where no positivity of a product of two unrelated elements is assumed.

\section{The exceptional characteristic}\label{sec:two}

We need to take an infimum over fields in Theorem~\ref{main:field}. A word conversion using divisions by two alone does not control what happens in characteristic two. We add a separate array of nine binary variables. For each row or column use a joint assignment partition as in Section~\ref{sec:encode}, allowing precisely the assignments with an even number of negative outcomes, except in the last column, which must have an odd number. These requirements use only idempotents, partition sums and conflicts against inconsistent binary parts. No division by two appears in their definition.

\begin{prop}\label{prop:char2}
The added array implies $1=0$ in every unital algebra of characteristic two satisfying the partition and conflict relations. Over $\Z[1/2]$ it is realized after a further amplification by four, with symmetric matrices.
\end{prop}
\begin{proof}
In characteristic two the sum of the three negative events in any line equals the prescribed parity times the identity. Indeed each negative part is the sum of matching assignment events by multiplication with the line partition. A line assignment is therefore counted as many times as it has negative outcomes. Modulo two this is the same for every allowed assignment in that line. Summing the six resulting equations counts every negative part twice and gives the contradiction $0=1$. This argument does not use matrix traces or the parity of an ambient dimension.

For two invertible put
\[
       Z=\begin{pmatrix}1&0\\0&-1\end{pmatrix},
       \qquad X=\begin{pmatrix}0&1\\1&0\end{pmatrix},
\]
and use
\[
   A=Z\otimes I,\quad B=I\otimes Z,\quad
   C=I\otimes X,\quad D=X\otimes I .
\]
Here $D$ denotes an operator only in this display and the next calculation. The pairs $A,D$ and $B,C$ anticommute and all other pairs commute. Take the array of signs
\[
                    \begin{pmatrix}
                      A&B&AB\\
                      C&D&CD\\
                      AC&BD&ACBD
                    \end{pmatrix}.
\]
The first two rows and first two columns have commuting entries with product one. The products $AC,BD$ commute by two sign changes. The same holds for $AB,CD$ and $ACBD=-ABCD$, giving commuting entries and product minus one in the last column. All signs are symmetric involutions. Their binary parts and the commuting products on lines give the required partitions.
\end{proof}

This is the usual parity-square mechanism from contextuality \cite{Peres,Mermin}. Here its purpose is to exclude an entire coefficient characteristic by an identity in the event algebra. Tensoring with the displayed four coordinates does not change any preexisting normalized rank. This proves the last assertion of Theorem~\ref{thm:encoding} and finishes its proof, with amplification $16m$.

\section{From a presentation to a packing optimum}\label{sec:penalty}

\subsection{A linear penalty}

Use the event presentation of Theorem~\ref{thm:encoding} for a system controlling $\alpha\in\cS$. Form a graph $H_0$ with a vertex for every event name and edges for all pairs in the same partition and all conflicts. Every vertex occurs in some partition. Write $B_1,\ldots,B_q$ for the list of partitions, counted with their presentation multiplicities, and let $e$ be the distinguished event. In any packing of $H_0$ in dimension $D$ put
\[
        r_p=\rk P_p,\qquad
        \de=\sum_{j=1}^q\left(D-\sum_{p\in B_j} r_p\right).
\]
Within a partition the products in both orders vanish, so each summand is the rank of $I-\sum_{p\in B_j}P_p$. In particular $\de$ is a nonnegative integer in every characteristic.

\begin{lem}[Defect transfer]\label{lem:transfer}
There are constants $K_1,K_2>0$ independent of field and dimension such that
\begin{align}
        |r_e-\alpha D|&\le K_1\de &&(\ch k\ne2),\label{eq:good}\\
                      D&\le K_2\de &&(\ch k=2).\label{eq:bad}
\end{align}
The first estimate also holds in the two orthogonal models.
\end{lem}

\begin{proof}
Over $\Z[1/2]$ take the free unital associative algebra in the event names. Let $J$ be the two-sided ideal generated by
\[
 p^2-p,\quad p p'\ \ (pp'\text{ an ordered edge}),\quad
                     1-\sum_{p\in B_j}p .
\]
In the quotient, Theorem~\ref{thm:encoding} recovers each original sign by $2p_+-1$. This formula ensures that upon evaluating in a packing, the recovered positive event is exactly $P_{p_+}$ even if the negative part does not fill its complement. Each residual of the sign system after substitution lies in $J$. For any such residual a finite expression therefore exists of the form
\[
                         \sum_{\nu=1}^{h} L_\nu g_\nu R_\nu,
\]
where each $g_\nu$ is one of the generators of the ideal. This assertion is about an ordinary algebraic ideal with finite sums. No closure in any topology is involved.

In a packing the first two types of generators evaluate to zero and each of the remaining ones has rank at most $\de$. By \eqref{eq:metric} the rank of the evaluated expression is at most $h\de$. The finite system thus has a common integer multiplier for all its residuals, over every admissible field, by applying the coefficient homomorphism from $\Z[1/2]$. Equation~\eqref{eq:control} gives \eqref{eq:good}.

In characteristic two use instead the free algebra over $\F_2$ with the same ideal generators. Proposition~\ref{prop:char2} shows that the identity belongs to this ideal. Evaluating a fixed finite expression for it gives \eqref{eq:bad} in every extension field of $\F_2$.
\end{proof}

The multipliers for the ideal membership can be found effectively from the presentation. Enumerate finite expressions as above and check coefficients of the finitely many words in each proposed equality. The existence proof guarantees termination for the required identities. This observation gives a size bound by a terminating procedure, without any assertion of a useful complexity estimate.

\subsection{Approximate models give genuine packings}

The converse must produce exact graph edge relations. Initially we have only matrices satisfying polynomial equations up to rank $o(D)$. A correction made to enforce one edge could in principle spoil another. The next argument enforces every edge by shrinking the images simultaneously.

\begin{lem}[Trimming]\label{lem:trim}
Let $H$ be a fixed finite graph. Suppose that in a sequence of dimensions $D$ we have matrices $A_p$ with
\[
       \rk(A_p^2-A_p)=o(D),\qquad \rk(A_p A_{p'})=o(D)
                 \quad\text{on every ordered edge}.
\]
There are packings $P_p$ with $\rk(P_p-A_p)=o(D)$. If over $\R$ the additional errors $\rk(A_p-A_p^{\mathsf T})$ are $o(D)$, the packings can be orthogonal.
\end{lem}
\begin{proof}
In the stated real case first symmetrize $A_p$ by averaging with its transpose. This costs $o(D)$ and preserves the order of the fixed polynomial errors. Repair each matrix by Lemma~\ref{lem:repair} to an exact idempotent $J_p$. Use the symmetric version over $\R$. All products $J_{p'}J_p$ on edges have rank $o(D)$.

Set
\[
             L_p=\im J_p\cap\bigcap_{p'\sim p}\ker J_{p'}.
\]
Within $\im J_p$ the codimension of $L_p$ is at most
$\sum_{p'\sim p}\rk(J_{p'}J_p)$ by restricting the maps and bounding the rank of their direct column. This is $o(D)$, since the number of neighbors is fixed. Let $\pi_p$ be a projection from $\im J_p$ onto $L_p$ and set $P_p=\pi_p J_p$. It fixes $L_p$, so it is idempotent. Its kernel contains $\ker J_p$. Since $L_{p'}\subseteq\ker J_p$ on every edge, $P_pP_{p'}=0$. Also the rank of $J_p-P_p$ equals the codimension just estimated. In the real case choose the orthogonal projections $\pi_p$ within $\im J_p$. Since $J_p$ was the orthogonal projection onto that space, $P_p$ is the orthogonal projection onto $L_p$.
\end{proof}

\begin{prop}\label{prop:approx}
In every admissible algebraic model and both orthogonal models, $H_0$ has packings with
\[
                        \de/D\longrightarrow0,\qquad
                        r_e/D\longrightarrow\alpha.
\]
\end{prop}
\begin{proof}
Fix a field and choose the symmetric sign approximations in Definition~\ref{def:control}. For the complex orthogonal model use the real sequence and extend scalars after trimming. Write $D_t$ for the initial dimensions. In the unital algebra
\[
 {\mathcal B}=
 \prod_t M_{D_t}(k)\Big/
       \{(A_t):\rk A_t/D_t\longrightarrow0\},
\]
the denominator is a two-sided ideal by \eqref{eq:metric} and subadditivity. Transpose descends to an involution since it preserves rank. The classes of the sign sequences solve the system exactly and are self-adjoint.

Apply Theorem~\ref{thm:encoding} in $\mathcal B$. For a fixed amplification factor $l$, the matrix algebra $M_l(\mathcal B)$ identifies with the corresponding quotient in dimensions $l D_t$. Indeed every block rank is bounded by the full rank and the sum of all block ranks bounds the full rank above. Thus the event solution has representatives in dimensions $D=lD_t$ with idempotence, edge, partition and transpose residuals all of rank $o(D)$. The original distinguished event was repeated diagonally, so its normalized rank tends to $\alpha$ by \eqref{eq:control}.

Apply Lemma~\ref{lem:trim}. Each event changes by rank $o(D)$, preserving the readout limit. All partition sums still differ from identity by rank $o(D)$, giving the required total deficit for genuine packings. The two model choices in the lemma give the desired results.
\end{proof}

\subsection{Optimizing a fixed finite objective}

For an integer $M$ give each event $p$ the weight
\[
           w_p=M\,|\{j:p\in B_j\}|+\mathbf 1_{\{p=e\}}.
\]
The weighted sum of ranks divided by dimension is exactly
\begin{equation}\label{eq:obj}
               Mq+\frac{r_e-M\de}{D}.
\end{equation}
Choose $M>K_1$ and $M\ge 2K_2$, also requiring $M\ge1$. By Lemma~\ref{lem:transfer} the weighted objective in an admissible model is at most
\[
                       Mq+\alpha-(M-K_1)\de/D.
\]
By Proposition~\ref{prop:approx} its supremum is $Mq+\alpha$. In characteristic two, \eqref{eq:bad} and $r_e\le D$ bound it by $Mq-1$.

Turn this into an unweighted graph $H$ by replacing event $p$ by $w_p$ independent vertices and joining all pairs of copies of conflicting vertices, including all edges arising from lists. A packing of $H_0$ repeats to give one on $H$. Conversely choose a maximum-rank copy at each event in any packing of $H$. These chosen idempotents give a packing of $H_0$ whose weighted objective is at least the unweighted one. Thus the suprema agree, and attainment in $H$ implies attainment of the weighted objective on $H_0$.

\begin{thm}[Graph conversion]\label{thm:graph}
For every controlled $\alpha$ a graph $G$ and an integer $N$ exist with common value $N-\alpha$ and
\[
                       \cH_f(G;k)\ge N+1\qquad(\ch k=2).
\]
If the input sign system has no exact positive-dimensional solution over an admissible field $k$, the corresponding fractional Haemers bound is unattained. The same applies to the orthogonal models if there is no exact solution over the corresponding field even without imposing symmetry.
\end{thm}
\begin{proof}
Let $n$ be the number of vertices of $H$ and choose $L=n$ in Theorem~\ref{thm:layer}. Take
\[
                       G=\ov{H^\sharp},\qquad N=L+n-Mq .
\]
The layer identity and Lemma~\ref{lem:fitting} give exactly the asserted values in the individual models. The strict lower bound in characteristic two proves the infimum assertion.

If a ratio is attained, Theorem~\ref{thm:layer} gives an attaining packing. By copy selection and \eqref{eq:obj} one must have $\de=0$ since $M>K_1$. The recovered signs then solve the input system exactly by Theorem~\ref{thm:encoding}. The absence of such a solution rules out the original attainment.
\end{proof}

\subsection{Rational nonattainment and a rate of approach}

\begin{cor}\label{cor:nonattain}
Every $\alpha\in\cS$ can be realized as in Theorem~\ref{thm:graph} with no finite attainment in any model. For each such graph there is a constant $\kappa>0$ such that every ratio of ambient dimension to common rank $r$ in the two orthogonal models and every fitting matrix ratio of block size $r$ in an admissible field is at least
\begin{equation}\label{eq:rate}
                       N-\alpha+\kappa/r .
\end{equation}
\end{cor}
\begin{proof}
Take any system for $\alpha$. Include a disjoint list of signs and equations controlling the irrational $u$ of Example~\ref{ex:golden}. Keep the original readout. Lemma~\ref{lem:arbitrary} supplies simultaneous symmetric approximations in the same dimensions and the original estimate is unchanged. Exact solutions are impossible, because $uD$ is not an integer. Now $\de\ge1$ in every event packing over an admissible field, so \eqref{eq:obj} bounds each packing objective in dimension $r$ by
\[
                        Mq+\alpha-(M-K_1)/r.
\]
This bound passes through copy selection. In the lower proof of Theorem~\ref{thm:layer}, a representation of common rank $r$ recovers a packing in dimension precisely $r$. The inequality there, before taking any infima, gives \eqref{eq:rate} with $\kappa=M-K_1$. The fitting-matrix statement follows by factoring through its rank as in Lemma~\ref{lem:fitting}.
\end{proof}

For rational $\alpha$ one could instead start with a partition into equally large parts realizing the fraction, with exact assignments in a common multiple of the denominator and all fixed amplification sizes. The graph conversion then produces attainment, since all the sign, partition and graph identities can be satisfied exactly. This distinguishes the arithmetic of a value from the attainment of a particular graph presentation.

\begin{proof}[Proof of Theorem~\ref{main:field}]
Use \eqref{eq:field}, Theorem~\ref{thm:rc} and Corollary~\ref{cor:ind} to obtain the required countable real closed field of infinite transcendence degree. Apply Theorem~\ref{thm:graph} and Corollary~\ref{cor:nonattain}. The explicit subfield assertion follows from Corollary~\ref{cor:ind}.
\end{proof}

\section{Simultaneous control of capacity and ranks}\label{sec:padding}

This section proves the common capacity assertion independently of the field construction. We retain the graph convention that the value in the orthogonal model is the projective rank of the \emph{complement}. Write $R(G)$ for $u(\ov G)$ in a fixed individual model. We take the infimum over fields only after computing each individual value.

\subsection{Operations on graphs}

Write $G\sqcup H$ for disjoint union and $G\vee H$ for the join, which adds all edges between the two vertex sets. Write $E_t$ for the edgeless graph of order $t$ and $C_5$ for the cycle on five vertices.

\begin{lem}\label{lem:add}
In every individual model,
\[
 \begin{aligned}
   R(G\sqcup H)&=R(G)+R(H),\\
   R(G\vee H)&=\max(R(G),R(H)),\\
   R(E_t)&=t .
 \end{aligned}
\]
For a common rank $r$ in a representation of $G\sqcup H$, its dimension is at least the sum of the minimum possible dimensions at that rank for $G,H$ separately.
\end{lem}
\begin{proof}
The complement of a disjoint union imposes all the cross conflicts. In the orthogonal model the spans of the images on the two sides are orthogonal, so their dimensions add. For general idempotents these spans need not be disjoint. We give the lower bound there by a different argument. Factor the representation as a fitting matrix as in Lemma~\ref{lem:fitting}. The two off-diagonal rectangles are zero. Its rank is the sum of the two diagonal block ranks, each at least the minimum dimension at the prescribed common rank. This proves the required lower bound in the algebraic model as well.

The opposite estimate uses direct sums of representations at the same rank. For any two choices of ranks one can first repeat each representation diagonally to attain a common multiple, preserving the ratios. Taking infima proves the disjoint union formula. For a join there are no cross conflicts in the complement. Restriction to a side gives the lower bound. For the upper bound use a common multiple as before and enlarge the smaller ambient space by zeros to the size of the larger. On this common space both assignments are permitted simultaneously. Finally a complete conflict graph requires the idempotent images to sum directly, and coordinate projections attain this dimension for $E_t$.
\end{proof}

\begin{lem}\label{lem:pentagon}
One has $R(C_5)=5/2$ over every field and in both orthogonal models. The cost is attained at common rank two.
\end{lem}
\begin{proof}
The conflict graph is also a pentagon. Assign to its vertices the five coordinate two-planes in a five-space with supports $\{i,i+2\}$ modulo five in cyclic order. Consecutive supports are disjoint. Conversely take any representation of the conflict pentagon of rank $r$ in dimension $D$. Write $U_i$ for the five images. A vertex image meets the sum of its neighbors trivially, since its idempotent fixes that image and kills both neighbors.

For arbitrary subspaces put $d(U,W)=\dim(U+W)-\dim W$. This function satisfies
\[
                 d(U,W)\le d(U,V)+d(V,W)
\]
by considering the image of $U+V+W$ modulo $W$ and then modulo $V+W$. Since $U_1$ meets $U_0+U_2$ trivially we have
\[
                     d(U_0,U_2)\le D-2r.
\]
Using $U_3$ gives $d(U_2,U_4)\le D-2r$. But $d(U_0,U_4)=r$ by the edge, hence $r\le2(D-2r)$. This gives the lower bound.
\end{proof}

\subsection{An explicit handle}

We use the orthonormal representation definition of the Lov\'asz number \cite{Lovasz}. A handle of cost at most $s$ consists of real unit vectors $u_i$ for the vertices and a unit vector $h$ with
\[
    u_i\perp u_j\ \text{on distinct nonedges},\qquad
                          |\langle u_i,h\rangle|^2\ge 1/s .
\]
The infimum cost is $\vartheta$. In the strong product two distinct words are adjacent precisely if in every position they coincide or are adjacent. Tensoring the handle and the representing vectors thus gives a handle of cost at most $s^j$ for the $j$th strong power. On an independent set the vectors are pairwise orthogonal, so Bessel's inequality bounds its size by $s^j$. This proves the bound on Shannon capacity $\Theta(G)=\sup_j\alpha_{\rm ind}(G^{\boxtimes j})^{1/j}$ that we need.

The pentagon has a handle of cost $\sqrt5$. Take the first coordinate of each vertex vector to be $5^{-1/4}$, with the remaining two coordinates equally spaced in cyclic order on the circle of radius $\sqrt{1-1/\sqrt5}$. The first axis is the handle. Distinct nonneighbors have inner product
\[
              \frac{1}{\sqrt5}+
                 \left(1-\frac1{\sqrt5}\right)\cos(4\pi/5)=0 .
\]
For disjoint unions the costs of available handles add as upper bounds. Place the ambient spaces orthogonally and give the two handles coefficients $\sqrt{s_1/(s_1+s_2)}$ and $\sqrt{s_2/(s_1+s_2)}$. For a join one can identify the handle directions and put their orthogonal complements in separate summands. This uses the maximum of the two costs. A graph of order $U$ has a handle of cost $U$ by the coordinate basis and the normalized all-ones vector.

\begin{prop}[Common padding]\label{prop:padding}
Given a finite nonempty family of graphs $D_i$, choose any integer $U$ at least their maximum order and at least one. Put $T=24U$ and
\[
                       G_i=(D_i\sqcup 10U C_5)\vee E_T,
\]
where the multiple means disjoint copies. Then in every individual model and also for the infimum over fields,
\[
                          R(G_i)=R(D_i)+25U
\]
with $R$ interpreted as the respective parameter. Every $G_i$ has diameter two, $\vartheta(G_i)=\Theta(G_i)=T$, and $\alpha_{\rm ind}(G_i^{\boxtimes j})=T^j$ for all $j\ge1$.
\end{prop}
\begin{proof}
By Lemmas~\ref{lem:add} and~\ref{lem:pentagon} the first side has value $R(D_i)+25U>T$ in each model, so the join gives the stated formula before taking any infimum over fields. Adding a common constant commutes with infima. On the other hand a handle on the first side costs at most
\[
                        U+10U\sqrt5<24U .
\]
Joining to $E_T$ gives a handle of cost $T$. The independent set of size $T$ supplies its $j$-fold Cartesian power as an independent set of size $T^j$, and the tensor handle gives the opposite bound, including the equality for $\vartheta$ at $j=1$. Distinct vertices in the edgeless side have distance two, and every pair has distance at most two by the join.
\end{proof}

Every graph in this family also has the same order if the $D_i$ have the same order. No such common order is necessary for the main theorem. The inequalities use an upper estimate on order only.

\begin{cor}\label{cor:nonpadding}
If the original ratio for some $D_i$ at rank $r$ is always at least its infimum plus $\kappa/r$ in an individual model, then this remains true after the padding of Proposition~\ref{prop:padding}. The estimate also survives adjoining isolated vertices.
\end{cor}
\begin{proof}
Restrict any representation of the padded graph to the first side of the join and use the fixed-rank lower bound of Lemma~\ref{lem:add}. The pentagons contribute at least $25U$ to the ratio at every rank, and the added isolated vertices give their exact number. The same argument applies to block fitting matrices by factorization.
\end{proof}

\section{Preserving whole ideals on a common scale}\label{sec:applications}

This section proves Theorems~\ref{main:tuple} and~\ref{main:mat}. In fact one can work over any fixed finitely generated subfield $F\subset\cK$. Define
\[
                   \mathcal I_F(x)=\{P\in F[X_1,\ldots,X_s]:P(x)=0\}.
\]
The main issue is the simultaneous preservation of all nonidentities. Approximating a point of a real algebraic set by nearby algebraic points can change its transcendence degree completely.

\begin{lem}[Nearby specialization]\label{lem:near}
Let $F\subset\cK$ be finitely generated as a field over $\Q$. For every $x\in\R^s$ and every neighborhood $O$ of $x$ there is a $y\in\cK^s\cap O$ and an isomorphism
\[
                       F(x_1,\ldots,x_s)\ \cong\ F(y_1,\ldots,y_s)
\]
fixing $F$ and sending $x_i$ to $y_i$ for all $i$.
\end{lem}
\begin{proof}
Choose a maximal algebraically independent subtuple $t=(t_1,\ldots,t_r)$ of $x$ over $F$. If $r=0$ all entries lie in $\cK$ by Theorem~\ref{thm:rc}, and we take $y=x$. Otherwise the field of the original entries is a finite separable extension of $F(t)$. Choose a primitive element $w$, using $w=0$ for the trivial extension. Write each $x_i$ as a rational function $R_i(t,w)$ with coefficients in $F$, choosing the coordinate functions themselves for the entries of $t$. All the chosen denominators are nonzero at $(t,w)$.

Let $f(t,W)$ be the monic minimal polynomial of $w$ over $F(t)$. We view the coefficients as rational functions in $r$ independent variables evaluated at $t$. Its derivative in $W$ does not vanish at $(t,w)$ by separability. On an open box around $t$ its coefficients are defined and the equation has a continuous real root $\omega(u)$ with $\omega(t)=w$ by the implicit function theorem. After shrinking the box, all $R_i(u,\omega(u))$ are defined and the resulting tuple is in $O$.

Since $\cK$ has infinite transcendence degree over $\Q$ and $F$ is finitely generated, there are $r$ elements in $\cK$ algebraically independent over $F$. Apply separate invertible rational affine changes to these elements so that the new tuple $u$ lies in the open box. This preserves independence over $F$. Substitution of $u$ for $t$ therefore gives a field isomorphism $F(t)\to F(u)$. In particular the polynomial $f(u,W)$ remains irreducible over $F(u)$. The real number $\omega(u)$ belongs to $\cK$ by Theorem~\ref{thm:rc}, and it has this irreducible polynomial over $F(u)$. Sending $w$ to $\omega(u)$ extends the field isomorphism. Set $y_i=R_i(u,\omega(u))$. These entries are the images of the $x_i$, as claimed.
\end{proof}

The field isomorphism in Lemma~\ref{lem:near} need not preserve the ordering. What is kept fixed is the value of every polynomial identity as a truth assertion. To keep a finite list of signs choose $O$ so that every listed polynomial nonzero at $x$ retains its sign. All the listed zeros, and indeed all other zeros over $F$, are then handled by the isomorphism.

\begin{thm}[Simultaneous specialization on one scale]\label{thm:special}
Let $F$ and $x$ be as in Lemma~\ref{lem:near}. Given an open neighborhood $O$ of $x$ and a finite list of polynomials over $F$, one can choose the graphs in Theorem~\ref{main:tuple} so that their transformed tuple $z$ lies in $O$, satisfies $\mathcal I_F(z)=\mathcal I_F(x)$ and preserves the signs of all listed polynomials. One may require the nonattainment estimate of Corollary~\ref{cor:nonattain} for each graph in the family, with its own positive constant.
\end{thm}
\begin{proof}
Choose a single rational affine map $q(v)=A-Bv$ with $B>0$ sending every original entry into $(0,1)$. Shrink $O$ so the same holds for all its tuples and so the nonzero signs are preserved. By Lemma~\ref{lem:near} there is $y\in O\cap\cK^s$ satisfying exactly the same rational relations over $F$ as $x$. Now every $\alpha_i=q(y_i)$ belongs to $\cS$ by \eqref{eq:field}. Apply Theorem~\ref{thm:graph} or its nonattainment refinement to these numbers. Let the resulting graph values be $N_i-\alpha_i$. Write $N_0=\max_i N_i$. Adjoin $N_0-N_i$ isolated vertices to the respective graphs, obtaining values $N_0-\alpha_i$ by Lemma~\ref{lem:add}.

Apply Proposition~\ref{prop:padding} after choosing $U$ for the enlarged orders. With $N=N_0+25U$ the resulting graph values satisfy
\[
             r_i=N-A+B y_i,\qquad
             y_i=\frac{A-N}{B}+\frac1B r_i .
\]
Thus the scale is rational, increasing and common. All requested identities and signs hold for $z=y$. Corollary~\ref{cor:nonpadding} gives the last assertion.
\end{proof}

\begin{proof}[Proof of Theorems~\ref{main:tuple} and~\ref{main:mat}]
Use $F=\Q$ in Theorem~\ref{thm:special}. The isomorphism in Lemma~\ref{lem:near} restricts to each field generated by a subtuple. The coordinate change taking $r_i$ to $z_i$ has a rational affine inverse. Thus corresponding subtuples of $r$ and $x$ have the same transcendence degree. The empty tuple has rank zero without requiring any graphs.

For a configuration in $\R^d$ use all its entries as the tuple. Include in the sign list the determinants whose rows are $1$ followed by the coordinates of any ordered $d+1$ points. Adding a common translation to the points leaves such determinants unchanged, and multiplying their coordinates by a common positive scalar multiplies them by its $d$th power. Thus even before undoing the scale the tuple of graph values preserves all these signs. The same argument applies to each coordinate projection by taking its own affine determinants.
\end{proof}

\subsection{Consequences for algebraic sets}

For an ideal $J$ of $F[X_1,\ldots,X_s]$ write $V_\R(J)$ for its real zero set. A point with $\mathcal I_F(x)=J$ will be called generic over $F$ for that ideal. The requirement is made explicitly, since a prime ideal can lack a real generic point.

\begin{cor}\label{cor:dense}
If an open subset of $\R^s$ meets $V_\R(J)$ in a point generic over $F$, then that open subset contains a common-scale tuple of graph values generic for $J$. The same is true for a finite Boolean combination of conditions $P>0$ and $P=0$ with coefficients in $F$ whenever such a generic point satisfies the conditions.
\end{cor}
\begin{proof}
Take the given point as $x$ in Theorem~\ref{thm:special}. For the Boolean case include every polynomial in the defining conditions in the sign list. Vanishing and nonvanishing for all of $F[X_1,\ldots,X_s]$ follow from the equality of ideals.
\end{proof}

\begin{ex}[Dependent entries with independent subtuples]
Let $s,t$ be algebraically independent over $\Q$, and consider
\[
                     x=(s,t,s+t,st).
\]
The kernel of evaluation is generated by $X_3-X_1-X_2$ and $X_4-X_1X_2$. Indeed substitution of the last two variables leaves a polynomial in the first two which vanishes only if it is identically zero. Every two-element subtuple is independent. For the last two entries this follows because $s,t$ are both roots of $Z^2-(s+t)Z+st$, so the extension is algebraic. For the four mixed pairs the missing independent generator is obtained by subtraction or division. Theorem~\ref{thm:special} produces four common-scale graph values satisfying the two identities, no further identities except their polynomial consequences, and all six pairwise independence assertions. An open region of permissible $(s,t)$ may be imposed simultaneously.
\end{ex}

\begin{ex}[A common scale is necessary for some geometric uses]
If the point configuration contains a midpoint $P_3=(P_1+P_2)/2$, a coordinatewise collection of unrelated rational rescalings can destroy that relation. The scale in Theorem~\ref{thm:special} preserves it already for the untransformed graph values, since the coefficients in $2P_3-P_1-P_2=0$ sum to zero. More generally any list of prescribed rational affine dependences of the points, and the nonexistence of any other such dependences, passes to the untransformed configuration by the same argument.
\end{ex}

\subsection{An obstruction for countable diagrams}

The restriction to finite tuples has content even if we ask only for identities and allow a different rational affine map at each coordinate. Here we fix the real or complex projective rank for definiteness.

\begin{prop}\label{prop:countable}
There is a countable real tuple whose rational polynomial identity ideal cannot be preserved by any countable list of rational affine images of projective ranks of finite graphs. Each finite subtuple admits the common-scale realization of Theorem~\ref{main:tuple}.
\end{prop}
\begin{proof}
Let $S$ consist of all rational affine images of all real or complex projective ranks of finite graphs. This is a countable set. Choose $t\in(0,1)\setminus S$. Take a tuple containing $t$ in the first position and, for each rational $q\in(0,1)$, one further entry $y_q=\sqrt{|t-q|}$. For each $q<t$ the identity
\[
                       y_q^2=t-q
\]
holds, while for each $q>t$ the identity is $y_q^2=q-t$. In any other real tuple satisfying even this list of identities the first entry is at least every rational below $t$ in the interval and at most every rational above it. Thus it equals $t$ and cannot belong to $S$. Finite subtuples are covered by Theorem~\ref{main:tuple}.
\end{proof}

The argument concerns countable identity diagrams. It gives no obstruction for a countable matroid specified only by the ranks of its finite subsets.

\section{Effective realization on a specified subfield}\label{sec:effective}

The definition of $\cK$ uses both a uniform inequality and the existence of approximation sequences. It does not provide a decision procedure for recognizing a successful system. We distinguish this issue from the constructive statement on the subfield singled out in \eqref{eq:mahlerfield}.

\begin{prop}\label{prop:computable}
Every element of $\cK$ is a computable real number. A controlled fraction is computable uniformly from its presentation, its distinguished event and an integer bound for its control constant, promised to satisfy Definition~\ref{def:control}.
\end{prop}
\begin{proof}
Use just the admissible field $\F_3$. For a requested error $2^{-t}$ enumerate all tuples in increasing positive dimensions over this field. The search ends when
\[
                       C\eta(X)<2^{-t}D ,
\]
where $C$ is the supplied integer bound. Every fixed dimension offers a finite search, and existence of the approximations guarantees termination. The rational $\rk P(X)/D$ is then within the requested error by \eqref{eq:control}. A controlled number has some finite presentation and some integer bound, hence is computable, with no uniform assertion from a presentation alone. The arithmetic of computable reals, including division by an individually specified nonzero real, now gives the result for $\cK$.
\end{proof}

The use of an admissible finite field in this proof is one advantage of a uniform definition. It avoids any exact tests on real matrices. The approximation used to evaluate a fraction is separate from the integer penalty that forces its value in a graph.

Write
\[
          \gamma_c=g_{2,c}(1/2),\qquad
          K_0=\Q(\gamma_3,\gamma_4,\ldots).
\]
Represent an element of $K_0$ by a rational function in a finite list of these constants, with a nonzero denominator. Represent a real number algebraic over $K_0$ by a nonzero polynomial in one variable over $K_0$ and a rational isolating interval with nonroot endpoints, containing just the designated distinct real root. Rational endpoints of the unit interval may be specified directly. We consider inputs meeting these promises.

\begin{thm}[Effective realization]\label{thm:effective}
There is a procedure which, from such a representation of $\alpha\in[0,1]$, gives a graph and an integer $N$ realizing $N-\alpha$ as in Theorem~\ref{main:field}. One may also require the nonattainment conclusion and a positive rational constant in \eqref{eq:rate}.
\end{thm}

\begin{proof}
We separate the tasks of sign determination, spectral separation, rank control and graph construction.

\smallskip
\noindent\emph{The ordered coefficient field.}
By Proposition~\ref{prop:ind} we can test exact equality in $K_0$ by clearing denominators and testing coefficients of an ordinary polynomial. To decide a strict sign once zero has been excluded, evaluate successive rational error intervals for the series. For example the tail after $i=n$ is bounded by $\sum_{i>n}c^{-i}$, which tends effectively to zero. Propagate rational intervals through the expression, refining until the denominator intervals avoid zero and the final interval avoids zero. Thus arithmetic and order comparisons in $K_0$ are effective.

Each occurrence of $\gamma_c$ can be implemented using $\theta_c$ by the rational identity
\[
                    \gamma_c=\frac{1-\theta_c}{2\theta_c}.
\]
A bound on the control constant for $\theta_c$ can be obtained directly from Section~\ref{sec:series}. For clarity, represent every rank error in units of the maximum input residual. For sums take the sum of the bounds, for multiplication by a fixed matrix on either side keep the bound, and for changing several factors sum their individual bounds. For a block matrix sum over all blocks. A telescoping step at exponent $h$ multiplies a fixed bound by $h$. A restriction step uses the finite number of variable occurrences in the coefficient equations after expansion, as in Lemma~\ref{lem:restrict}. These rules give integer multiples of $(h+1)$ in Proposition~\ref{prop:geometric}. With $z=1/2$ and $b=2$, the two summations can be bounded by the geometric factors $2$ and $(1-2/c)^{-1}$, respectively, since $h_i+1=2^i$. The normalization divides by at least one. Each arithmetic operation of Section~\ref{sec:ops} has a bound given by the same finite rules, using a certified positive rational lower bound whenever a division by a fixed positive number occurs. Such a lower bound is obtained by refining the error intervals. Hence any specified element of $K_0$ in the unit interval has an effective system and an integer control bound.

\smallskip
\noindent\emph{Separating the chosen real factor.}
Make the input polynomial monic and squarefree by the Euclidean algorithm and division by the gcd with its derivative. Write the result as $f$. We need no factorization algorithm over $K_0$. In place of the field in Lemma~\ref{lem:basis} use the finite-dimensional commutative algebra
\[
                           B=K_0[X]/(f).
\]
For degree one the answer is already in $K_0$. Otherwise the distinct complex roots give exactly the same real coordinate space $W$ as in that lemma, with evaluation at the sought root as first coordinate. The proof by a Vandermonde matrix works without irreducibility. Rational linear combinations of residue classes of powers are dense in $W$. The element of $B$ used for multiplication may have several different components even when $B$ has zero divisors. The only requirement on those components is the strict separation of their moduli and positivity of the resulting matrix.

We describe why the strict search is effective. All roots of a monic squarefree polynomial of degree $d$ with computable coefficients can be approximated to arbitrary precision as a list of separated disks. One elementary certification enumerates $d$ disjoint disks with rational complex centers $a$ and positive rational radii $r$ smaller than the desired error. On each require
\[
       |f(a)|+\sum_{j=2}^d |f^{(j)}(a)|r^j/j!
                               < |f'(a)|r .
\]
This strict test is semidecidable by approximations. By Rouch\'e's theorem comparing with the linear term each disk has one root. Such disks exist by simplicity of the roots. Require additionally that one disk has real center and lies above the interior of the prescribed isolating interval in the sense that its real diameter lies there. By conjugation and uniqueness its root is the designated real root. Enumerate these certificates by dovetailing the strict tests. In subsequent searches one can refine by requiring smaller disks contained in the previous ones.

Enumerate candidate bases of $B$ and elements $u$ with rational coordinates in the powers basis. Test the basis condition and positivity of all multiplication matrix entries in $K_0$. Require positive evaluations of the basis at the designated root, and require $u$ there to exceed one and at every other root to have modulus less than one. All remaining tests are strict, so dovetailing succeeds by the density argument of Lemma~\ref{lem:basis}. Let $A$ be the resulting matrix. In the row convention it is diagonalized over $\C$ by the columns of the evaluations of the basis at the $d$ roots, a matrix denoted by $V$.

\smallskip
\noindent\emph{Effective eigenvector control.}
The numerical lemma in Section~\ref{sec:rec} can here be bounded without computing a quotient norm. Use the maximum vector norm and its induced matrix norm. Find rational upper bounds for $\|V\|,\|V^{-1}\|$ by approximation and a rational $\tau<1$ strictly greater than the moduli of the $d-1$ small eigenvalues. Suppose the error in the vector recurrence is bounded by $C(h+1)\eta$ in maximum norm, obtainable by the rank rules above. Each coordinate of $V^{-1}a(0)$ other than the first then has modulus bounded by
\[
                       \|V^{-1}\|C\eta/(1-\tau)^2
\]
by iterating its scalar recurrence. Thus $a(0)$ differs from a multiple of the first column of $V$ by at most $\|V\|\|V^{-1}\|C\eta/(1-\tau)^2$. Projecting off the normalized first column by the coordinate sum costs a factor of at most $1+d$ in maximum norm. Adding the normalization error from \eqref{eq:rec} bounds all the desired readouts.

Express $X\bmod f$ and $1$ in the chosen basis of $B$. Their first evaluations are $\alpha$ and $1$, so the quotient calculation of Theorem~\ref{thm:rc} applies. All signs needed for implementing the final bounded arithmetic can be decided here. Indeed a polynomial $h$ over $K_0$ vanishes at the designated root exactly when the monic $\gcd(f,h)$ has that root. The gcd divides the squarefree polynomial $f$. Its real roots are simple, so it has the designated root precisely when it changes sign between the isolating endpoints. If the test excludes zero, interval refinement gives the sign. This also permits rational functions at the root with nonzero denominators. Consequently the arithmetic gives an effective control constant for the desired fraction.

\smallskip
\noindent\emph{The graph.}
All constructions of Sections~\ref{sec:graphs}--\ref{sec:penalty} are finite. The only potentially unbounded search at this stage is for finite expressions of ideal membership, which terminates as shown after Lemma~\ref{lem:transfer}. Thus an integer penalty, the graph and $N$ can be supplied. The extra system of Corollary~\ref{cor:nonattain} is fixed, and choosing the penalty at least one larger than an integer upper bound for $K_1$ permits $\kappa=1$ in \eqref{eq:rate}.
\end{proof}

\begin{remark}
Theorem~\ref{thm:effective} asks for a polynomial over a specified ordered field and an isolating interval. A general program approximating a real number even with an error schedule does not supply these data. Nor is there a bound here of polynomial size on the graph produced by the procedure.
\end{remark}

\section{Further questions}

The results separate a sufficient arithmetic structure on rank values from the problem of describing all graph values. The controlled fractions enjoy two properties which a general graph optimum need not visibly satisfy. There is a single system whose small residual forces a two-sided rank estimate, and the approximations work even over a fixed finite field. It would be useful to know which common values of graphs admit a converse construction after rational normalization.

A more quantitative question concerns the graphs attached to rational unattained optima. Corollary~\ref{cor:nonattain} gives a loss at least inverse linear in the common rank. The growth of the finite shift models, the amplification by assignments, and the trimming of approximate packings all enter an upper estimate. Is an inverse linear loss achieved along an infinite sequence of ranks for any rational unattained example in the simultaneous models?

Finally, the padding argument intentionally fixes the Shannon capacity at an integer. It shows that the arithmetic of the graph ranks can vary while the independence numbers of all strong powers are held fixed. It does not transfer the transcendence assertions to Shannon capacity.

\end{document}